\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{textcomp}
\usepackage[ngerman,english]{babel}
\usepackage[leqno]{amsmath}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{array}
\usepackage{longtable}
\usepackage{enumitem}
\usepackage{multicol}
\usepackage{newunicodechar}
\usepackage{needspace}
\usepackage{tikz}
\usepackage{url}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=1,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\newunicodechar{§}{\S{}}
\newunicodechar{“}{``}
\newunicodechar{”}{''}
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Paul Gordan, Three Short Works, 1862–1875: On the Geodesic Line, On the Transformation of the Theta Functions, On the System of Forms of Binary Forms. AI-transcribed originals and English AI translation},
pdfsubject={De linea geodetica. Ueber die Transformation der Theta Funktionen. Ueber das Formensystem binaerer Formen. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Paul Gordan},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\newcommand{\BookName}{Gordan-Three-Short-Works-}

\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\makeatother
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=\BookName#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\raggedright\hyphenpenalty=10000\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\needspace{5\baselineskip}\noindent{\large\bfseries\color{Ink}#1}\par\nobreak\smallskip}
\newcommand{\THead}[1]{\noindent{\sffamily\footnotesize\bfseries\color{Ink}\makebox[.112\linewidth][l]{}\hfill\makebox[.098\linewidth][r]{#1}\makebox[.098\linewidth][r]{ENGLISH}}\par\vskip 6pt\Rule}
\newcommand{\PagesOf}[1]{\makebox[.098\linewidth][r]{\sffamily\bfseries\Go{\Here-#1}{\PageFor{\Here-#1}}}\makebox[.098\linewidth][r]{\sffamily\bfseries\Go{\Other-#1}{\PageFor{\Other-#1}}}}
\newcommand{\RowLabel}[2]{\vtop{\hsize=.112\linewidth\raggedright\leavevmode\sffamily\color{Ochre}\bfseries\strut #1\par\ifstrempty{#2}{}{\vskip 1pt{\normalfont\sffamily\footnotesize\leavevmode\color{Ink}\strut #2\par}}}}
\newcommand{\TRow}[5]{\par\vfil\noindent\hbox to\linewidth{\RowLabel{#2}{#3}\parbox[t]{.69\linewidth}{\raggedright\Go{\Here-#1}{\strut\foreignlanguage{ngerman}{#4}}\par\vskip 1pt\Go{\Other-#1}{\itshape\strut#5}}\hfill\PagesOf{#1}}\par\vfil\Rule}
\newcommand{\DRow}[4]{\par\vfil\noindent\hbox to\linewidth{\RowLabel{#2}{#3}\parbox[t]{.69\linewidth}{\raggedright\Go{\Other-#1}{\strut#4}}\hfill\PagesOf{#1}}\par\vfil\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill Contents\enspace\Go{list-1}{1862}\enspace\Go{list-2}{1863}\enspace\Go{list-3}{1875}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{edition}{Edition}\hfill\thepage}\par}
\newlanguage\GorLatin
\newcommand{\LatinWords}{\language\GorLatin\lefthyphenmin=2 \righthyphenmin=2 }
\newcommand{\LA}[1]{{\LatinWords #1}}
\newcommand{\GLQ}{“}\newcommand{\GRQ}{”}\newcommand{\gq}[1]{\GLQ#1\GRQ}

\newcommand{\ReadText}[8]{\begingroup\renewcommand{\Work}{#1}\renewcommand{\Here}{#1-#2}\renewcommand{\Other}{#1-#3}\renewcommand{\HereName}{#4}\renewcommand{\OtherName}{#5}\renewcommand{\Year}{#6}%
 \bookmark[dest=\BookName #1-#2-title,level=1]{#7}\setcounter{footnote}{0}\ifdefstring{\Work}{L}{\renewcommand{\SecLevel}{3}}{}\gdef\Chap{}\gdef\ChapPlace{}\csname Speak#2\endcsname\input{#8}\clearpage\endgroup}
\newcommand{\Work}{L}\newcommand{\Year}{1862}\newcommand{\Chap}{}\newcommand{\SecLevel}{2}
\newcommand{\OtherName}{English}\newcommand{\HereName}{Latin}\newcommand{\Here}{L-la}\newcommand{\Other}{L-en}
\newcommand{\ListKey}{\csname ListKey\Work\endcsname}\newcommand{\GlossKey}{\csname GlossKey\Work\endcsname}

\newmarks\PlaceMarks
\newmarks\FolioMarks
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}%
 \edef\TopFolio{\firstmarks\FolioMarks}\edef\ToList{\ListKey}\edef\ToGloss{\GlossKey}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Gordan, Three Short Works}\quad\Year, \HereName\enspace\textcolor{Hairline}{/}\enspace\firstmarks\PlaceMarks%
 \hfil\Go{\ToList}{Contents}\quad\Go{\ToGloss}{Glossary}\quad\Go{symbols}{Notation}\quad
 \Go{\Other-f-\TopFolio}{\OtherName\enspace\(\rightarrow\)}}\kern4pt\Rule}\endgroup}
\makeatletter
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\vbox{\hbox to\textwidth{\sffamily\footnotesize\Go{cover}{\bfseries Gordan, Three Short Works}\quad\textcolor{Ink}{Editorial appendix}\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newcommand{\PlacePrint}[4]{\csgappto{GorSide@#3}{\put(192mm,\dimexpr#4sp-\paperheight\relax){%
 \makebox[13mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2}{\FolioLabel{#1}{#2}}}}}}
\AddToHook{shipout/foreground}{\csname GorSide@\number\c@page\endcsname}
\newcommand{\FolioLabel}[2]{\ifcsname Bare@\@car#1\@nil-#2\endcsname[#2]\else#2\fi}
\@for\X:=L-41,L-42,T-19,T-21,T-22\do{\expandafter\let\csname Bare@\X\endcsname\relax}
\newcommand{\WriteFolio}[1]{\AtKey{\Here-f-#1}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X}

\newcommand{\FolioM}[1]{\ifmeasuring@\else\marks\FolioMarks{#1}\hbox to 0pt{\WriteFolio{#1}\hss}\fi}
\newcommand{\PendingFolio}{}

\newcommand{\TakeFolio}{\PendingFolio\gdef\PendingFolio{}}
\makeatother
\newcommand{\Example}[1]{\AtKey{\Here-example-#1}}
\newcommand{\SecMarkText}{}
\newcommand{\ChapName}[1]{Chapter~\ifcase#1\or I\or II\or III\or IV\or V\or VI\or VII\or VIII\or IX\fi}

\newcommand{\ChapPlace}{}
\newcommand{\SecNeed}{7}
\newcommand{\GSec}[3][]{\par\addvspace{20pt plus 4pt}\Needspace{\SecNeed\baselineskip}\gdef\SecNeed{7}\marks\PlaceMarks{\ChapPlace\S\,#2}%
 {\centering\TakeFolio\edef\X{\noexpand\Drop{\Here-s-\Chap#2}{\SecLevel}}\X{\SecMarkText}\Go{\Other-s-\Chap#2}{\S\,#2.}\ifstrempty{#3}{}{\enspace\textbf{#3}}\par\ifstrempty{#1}{}{\nobreak\vskip 2pt #1\par}}\nobreak\vskip 9pt\relax}

\setlist[enumerate]{topsep=2pt,itemsep=0pt,parsep=0pt,partopsep=0pt}
\makeatletter\newcommand{\GRef}[2]{\begingroup\tagsleft@false\let\veqno\@@eqno\begin{equation}\tag*{#1}#2\end{equation}\endgroup\ignorespaces}\makeatother
\newsavebox{\GCell}
\newcommand{\GCellEnd}{\egroup\ht\GCell=\dimexpr\ht\GCell+4pt\relax\dp\GCell=\dimexpr\dp\GCell+4pt\relax\box\GCell}

\newcommand{\GDitto}{\kern.4em\quotedblbase\kern2.2em\quotedblbase}

\newcommand{\GOp}[4]{\sbox0{$\displaystyle#1_{#2}^{#3}$}\sbox2{$\displaystyle#1$}#1_{#2}^{#3}\kern-.5\dimexpr\wd0-\wd2\relax{\vphantom{#1}}_{#4}\,}
\newcommand{\GSum}[3]{\GOp{\sum}{#1}{#2}{#3}}
\newcommand{\tg}{\operatorname{tg}}\newcommand{\arc}{\operatorname{arc}}

\AtBeginDocument{\frenchspacing}
\let\Gamma\varGamma \let\Delta\varDelta \let\Theta\varTheta \let\Lambda\varLambda \let\Xi\varXi \let\Pi\varPi
\let\Sigma\varSigma \let\Upsilon\varUpsilon \let\Phi\varPhi \let\Psi\varPsi \let\Omega\varOmega \let\rho\varrho
\DeclareTextSymbol{\textlongs}{TS1}{115}\DeclareTextSymbolDefault{\textlongs}{TS1}
\DeclareUnicodeCharacter{017F}{\textlongs}

\makeatletter\def\hdots@for#1#2{\multicolumn{#2}c{\m@th\dotsspace@1.5mu\mkern-#1\dotsspace@
 \xleaders\hbox{$\m@th\mkern#1\dotsspace@.\mkern#1\dotsspace@$}\hskip 2.1em plus 1fill\mkern-#1\dotsspace@}}\makeatother
\allowdisplaybreaks[1]
\AtBeginDocument{\mathchardef\GorMathComma=\mathcode`\,\relax\mathcode`\,="8000\relax}
{\catcode`\,=\active\gdef,{\GorMathComma\penalty\relpenalty}}
\begin{document}
{\LatinWords
\hyphenation{%
ab-ji-cien-dum ab-so-lu-tis ab-sol-vis-sem ac-ce-da-mus ac-ce-dens ac-ce-den-tem ac-ci-dit ac-cu-ra-tam ac-cu-ra-te ac-cu-ra-tis-si-me ac-cu-ra-tius ad-den-do
ad-dic-tus ad-di-tum ad-du-ca-tur ad-duc-to ad-dun-tur adep-tus ad-hi-be-mus ad-hi-be-re ad-hi-bi-ta ad-hi-bi-tis ad-hi-bi-to ad-huc
ae-qua ae-qua-le ae-qua-tio ae-qua-tio-ne ae-qua-tio-nem ae-qua-tio-nes ae-qua-tio-ni-bus ae-qua-tio-nis ae-qua-tor ae-qua-to-re ae-qua-to-rem ae-qua-to-ris
ae-que ae-quum af-fi-ciat af-fui al-ber-tus alia-rum ali-cu-bi ali-cu-jus ali-qua ali-quem ali-quod al-mae
al-te-ra al-te-ram al-ter-nis al-te-ro al-te-rum amo-re am-plec-te-rer am-plis-si-mo ana-li-sto-rum ana-ly-ti-cas an-ceps an-gu-li
an-gu-lis an-gu-lo an-gu-lo-rum an-gu-los an-gu-lum an-gu-lus an-gu-stio-ri-bus an-ni an-nis an-nos an-num ap-pa-reat
ap-ta ap-tam ap-ti ap-tio-res ar-bi-tra-les ar-cum are-nam ar-gu-men-tan-di ar-gu-men-ta-tio ar-ti-fi-cio-si as-se-cu-ta as-su-mit
astro-no-mi-cis ato-mo-rum at-que at-qui at-ta-men at-ti-net au-di-vis-sem au-gen-tur au-tem azi-mut be-ro-li-nen-sem be-ro-li-ni
bes-sel bi-nae bi-no-mi-cum bi-par-tien-tes bra-niss bre-ves bre-via bre-vior bre-vis-si-ma bre-vis-si-mae bre-vis-si-mam ca-de-re
cal-cu-lis cal-cu-los cal-cu-lum ca-pit ca-pi-te ca-pi-tis ca-put cau-sa ce-le-ri-ta-te ce-le-ri-ta-tem cer-ta cer-ta-mi-ne
cer-ti ce-te-ris cir-cu-li cir-cu-lis cir-cu-lo cir-cu-los cir-cu-lum cir-cu-lus clas-si coef-fi-cien-tes co-gi-ta-ri co-gno-sce-rem
co-gno-sci com-mo-tus com-pa-ras com-pa-ra-ta com-pli-men-tum com-po-si-tum com-pu-tan-dae com-pu-tan-dam com-pu-tan-das com-pu-tan-di com-pu-tan-dum com-pu-tan-tes
com-pu-tan-tur com-pu-ta-re com-pu-ta-ri com-pu-ta-tio-ni com-pu-ta-tu com-pu-ta-tus com-pu-te-mus com-pu-ten-tur com-pu-te-tur con-ce-di-mus con-ce-di-tur con-di-tio-ne
con-fi-ci-tur con-fu-gien-dum con-sen-ta-neum con-se-qui-mur con-si-de-ra-bi-mus con-si-de-ra-re con-si-de-ra-vi-mus con-si-de-re-mus con-si-sta-mus con-stans con-stan-tem con-stan-tes
con-stan-ti con-stan-tis con-stat con-stet con-sti-tuen-da con-sti-tue-re con-ten-do con-ti-neat con-ti-nea-tur con-ti-nens con-ti-nent con-ti-nen-tem
con-ti-nen-tes con-ti-nen-tur con-ti-ne-re con-ti-net con-tra-rium con-tu-li con-ve-nien-tem con-ve-nien-ter con-ve-nit con-ver-gen-tes con-ver-sio-nis coor-di-na-ta-rum
coor-di-na-tas coor-di-na-tis cor-po-rei co-si-nus cour-not cre-scat cre-scen-te cre-scen-tis cre-sce-re cui-vis cu-jus cu-ju-sli-bet
cu-ju-smo-di cu-ju-svis cu-ju-svi-smo-di cum-pu-ta-ri cur-ren-tium cur-sum cur-va cur-vae cur-vam cur-va-rum cur-vas dan-tur
da-vid de-be-re de-ce-di-tur de-du-ce-re de-du-ci de-du-cun-tur de-fi-nian-tur de-fi-nien-dam de-fi-nien-do de-fi-ni-re de-fi-ni-ri de-fi-ni-ta
de-fi-ni-tae de-fi-ni-tio de-fi-ni-tio-nem de-fi-ni-to de-fi-ni-tum de-fi-ni-tur de-fi-ni-tus de-fle-xi-mus dein-ceps dein-de de-li-ciis de-mo-cri-ti
de-mon-stran-dae de-mon-stran-dum de-mon-stra-tum de-mon-stra-vi-mus de-ni-que de-scen-di de-scrip-ta de-sie-rit de-si-nit de-ter-mi-na-bi-les de-ter-mi-nan-das de-ter-mi-nan-dum
de-ter-mi-na-re de-ter-mi-na-ri de-ter-mi-na-tur dex-tro di-ca-mus dif-fe-ren-tem dif-fe-ren-tia dif-fe-ren-tiae dif-fe-ren-tia-li dif-fe-ren-tia-li-bus dif-fe-ren-tia-lium dif-fe-ren-tiam
dif-fe-ren-tia-mus dif-fe-ren-tian-do dif-fe-ren-tia-tio-ne dif-fer-re dif-fert dif-fe-runt dif-fi-ci-lius dif-fi-cul-ta-tes di-gni-ta-tes di-gni-ta-tum di-li-gen-ter di-lu-ci-de
di-sce-rem di-sci-pli-na di-sci-pli-nis di-scre-pan-tia di-scre-pa-re di-scre-pat di-scus-sio di-scus-sio-ne di-squi-si-tio di-squi-si-tio-ne dis-ser-ta-tio dis-sol-ven-do
di-vi-den-do di-vi-dit di-vi-sio di-xi-mus doc-tri-nae doc-tus do-cui-mus do-nec dua-bus duc-ta duo-bus duo-de-ci-mum
duo-rum ea-dem ea-rum ef-fi-cit ef-fi-ci-tur eji-cien-do ejus-dem eju-smo-di ele-gan-tio-rem ele-men-ta ele-men-to-rum ele-men-tum
eli-ciun-tur el-lip-seos el-lip-ti-cas el-lip-ti-cis elu-cet em-pi-ri-cae em-pi-ri-cas enu-clean-dam eo-dem eo-rum erep-tam er-go
er-ror eru-di-tus es-se es-set et-si eun-dem eva-dat eva-de-re eva-ne-scat eva-ne-scen-te eva-ne-sce-re eva-ne-scunt
evan-ge-li-cae evo-lu-ta evo-lu-tae evo-lu-ta-rum evol-ven-dae evol-ven-tes evol-vi-mus ex-ce-dens ex-ce-den-te ex-ce-dit ex-cel-len-tis-si-mo ex-cen-tri-ci-tas
ex-cen-tri-ci-ta-te ex-cen-tri-ci-ta-tis ex-em-plo ex-eun-tem ex-eun-tes ex-hi-beat ex-i-gua ex-i-stat ex-i-ste-re ex-i-stit ex-i-stunt ex-or-dio
ex-or-dium ex-or-sa ex-pli-can-da ex-pli-can-dae ex-pli-can-tur ex-pli-ca-ri ex-pli-ca-tis ex-pli-ci-te ex-pli-ci-tum ex-pri-ma-mus ex-pri-man-tur ex-pri-mat
ex-pri-mi ex-si-stat ex-ster-nas ex-sti-tis-se ex-ten-sio ex-ten-sio-ne ex-ten-sio-nem ex-ten-sio-nes ex-ten-sio-ni ex-ten-sio-nis ex-ten-sio-num ex-tra
ex-tre-ma ex-tre-mis ex-tre-mum fa-ci-le fa-cil-li-me fa-ci-mus fac-to fac-to-rem fi-dei fie-ri fin-gen-tes fi-ni-ta
fi-ni-tae flo-ret for-mae for-mam for-mas for-ma-tus for-mu-la for-mu-lae for-mu-lam for-mu-la-rum for-mu-las for-mu-lis
for-te frac-tio-nis fra-n-ke-n-hein fre-quen-ta-re fre-quen-ta-vi fri-de-ri-ca fri-de-ri-cia-num frie-den-thal func-tio func-tio-nem func-tio-nes func-tio-ni
func-tio-ni-bus func-tio-nis func-tio-num fun-da-men-ta fun-da-men-tis gal-le gal-li-ca gau-deo ge-ne-ra ge-ne-re ge-ne-ris ge-ne-va
ge-ne-vam gen-te ge-nus geo-de-ti-ca geo-de-ti-cae geo-de-ti-cam geo-de-ti-ca-rum geo-de-ti-cas geo-de-ti-cis geo-do-ti-cae geo-me-tri-cis gor-dan
gra-dus gra-tias gra-ves gra-vis-si-ma gra-vis-si-mae gra-vis-si-mi gym-na-sii gym-na-sium ha-beat ha-be-bo ha-be-mus ha-ben-da
ha-ben-tium ha-beo ha-be-re ha-be-ri ha-bet ha-bi-ta hac-te-nus ha-rum hi-sto-ri-cis hu-jus iden-ti-ta-te iden-ti-ta-tem
iden-ti-ta-tes ideo-que igi-tur iis-dem il-la il-lae il-la-tis il-li il-lo il-los il-lud il-lu-stre-mus
im-mo-bi-lem inau-gu-ra-lis in-cli-na-ta in-cli-na-ta-rum in-cli-na-tio in-clu-sae in-clu-sam in-cre-men-to in-de in-di-ci-bus in-duat in-du-ca-mus
in-du-ca-tur in-du-cen-da in-du-cen-tes in-du-ce-re in-du-ci-mus in-du-ci-tur in-duc-to in-due-re in-duit in-fi-ni-ta in-fi-ni-te in-fi-ni-to
in-fi-ni-tum ini-tio in-sint in-sti-tui-mus in-sti-tu-to in-struc-tus in-te-gra-le in-te-gra-li in-te-gra-lia in-te-gra-li-bus in-te-gra-lis in-te-gran-do
in-te-gra-tio-nis in-te-gro-rum in-te-grum in-tel-le-xi-mus in-tel-li-ga-tur in-tel-li-gen-da in-tel-li-gi in-tel-li-gi-tur in-ter in-ter-ce-dens in-ter-ce-den-te in-ter-ce-den-tes
in-ter-dum in-te-rest in-te-r-jec-tum in-ter-rum-pi-mus in-tra in-tue-mur in-ve-nia-tur in-ve-nien-dum in-ve-ni-mus in-ve-niun-tur in-ver-sa in-ver-ti-mus
ip-sa ip-sam ip-si ip-sius ip-sum ir-ra-tio-na-le ita-que item-que ite-rum iti-ne-ra iti-ne-re iu-ziv
ja-cen-tem ja-co-bi jam-que joa-chi-m-sthal junc-tae jun-gi-tur ju-n-k-mann kum-mer la-bel la-te-ra la-te-re la-ti-tu-di-ne
la-ti-tu-di-nem la-ti-tu-di-nes la-ti-tu-do lec-tio-ni-bus le-gen-dre li-bel-lo li-bet li-ceat li-cet li-mi-te li-mi-tes li-mi-ti-bus
li-mi-tum li-nea li-neae li-neam li-nea-rum li-neas li-neis lin-gua lit-te-ra-rum lit-te-ris lo-co lon-ge
lon-gi-tu-di-nem lon-gi-tu-di-nes lon-gi-tu-di-nis lon-gi-tu-do lon-gius lu-geo ma-gis ma-gna ma-jor ma-jo-rem ma-jus ma-neat
ma-nent ma-net ma-ni-fe-stum ma-the-ma-ti-cam ma-the-ma-ti-cis ma-the-ma-ti-co ma-tre ma-tu-ri-ta-tis ma-xi-ma ma-xi-mas ma-xi-me ma-xi-mis
mdcc-cxx-x-vii me-lius mem-bri mem-bro-rum mem-brum me-mi-ni-mus mer-ca-to-re mer-ca-to-ri mer-ca-tu-rae me-ri-dia-ni me-ri-dia-no me-ri-dia-num
me-ri-dia-nus me-ri-tis me-tho-dum me-tie-mur mi-hi mi-ne-ra-lo-gi-cis mi-ni-ma mi-ni-mae mi-ni-mam mi-ni-ma-rum mi-ni-mis mi-ni-mo
mi-ni-mum mi-ni-mus mi-nor mi-no-rem mi-nus min-uun-tur mis-sus mo-do mo-men-ta mo-men-ti mo-men-to mo-ra-bar
mo-re mor-te mo-tio-ne mo-tus mo-ven-te mo-ve-tur mul-ta-rum mul-ti-pli-ca-tae mul-ti-plo-rum mul-to mul-tum mu-ta-tio
nam-que na-scen-ti-bus na-tus ne-ces-sa-rias ne-ces-se ne-ga-ti-va ne-ga-ti-vo ne-ga-ti-vo-rum ne-ga-ti-vum ne-glec-ta ne-gli-gi ne-go-tia
ne-go-tiis neis-sam ne-que ne-queat ne-quit neu-mann ni-hil ni-mi-rum ni-si no-bis no-mi-na-mus no-mi-na-re
no-mi-na-tur no-mi-ne no-mi-ne-tur non-dum non-nul-la nor-ma nor-ma-lem nor-ma-li no-stra no-strae no-stram no-stras
no-strum no-ta no-tan-do no-tis no-tis-si-ma no-to no-tum nou-vel-le no-va no-vam nul-la nul-lum
nu-me-ris nu-me-ro-rum nu-me-ros nu-me-rum nun-quam ob-sta-re ob-ti-ne-mus ob-tu-tu oc-cur-rit omit-ten-dum om-ne om-nem
om-nes om-nia om-ni-bus om-ni-no om-nis om-nium opor-tet op-ti-me opu-scu-lum or-di-ne or-na-tum osten-di-mus
osten-dit pal-ma pa-ra-gra-pho par-te par-tem par-tes par-tia-li-ter par-ti-bus par-tim par-vo-rum pa-tre pa-tris
paul-lo paul-lu-lum pau-lus pen-deant pe-rac-tos per-co-gni-ta per-cur-so per-di-sce-rem pe-rin-de pe-rio-di pe-rio-di-ci-ta-tem pe-rio-dis
pe-rio-do pe-rio-do-rum pe-rio-dum pe-rio-dus per-mo-tus per-pe-tuo per-spi-cuum per-ti-nent per-ti-nen-tium pe-ti-tur pe-tun-tur phi-lo-so-phi-cis
phi-lo-so-pho-rum phy-si-cis pla-ceat pla-cet pla-na pla-na-rum pla-ne pla-no pla-nus ple-rum-que po-li-ti-cis po-na-mus
po-nen-da po-nen-di po-nen-do po-nen-dum po-nen-dus po-ne-re po-ni-mus por-ro po-si-ta po-si-tis po-si-ti-va po-si-ti-vo-rum
po-si-ti-vum po-si-to po-si-tos pos-se pos-sint pos-sit pos-su-mus pos-sunt po-ste-rio-ri po-ste-rio-ri-bus po-ste-rius post-quam
po-stre-mae po-sui-mus po-test prae-cep-to-ri-bus prae-ci-pi-ter prae-ma-tu-ra prae-mis-sis prae-stant prae-su-mi-mus prae-ter prae-te-ri-ti pri-ma
pri-mi pri-mo pri-mum prin-ci-pia prio-ri prio-rum priu-squam pri-va-tim pro-bl pro-ce-dens pro-du-ca-tur pro-duc-ta
pro-fes-so-re pro-fes-so-rem pro-gre-dien-tes pro-gre-dien-tis proin-de pro-mo-ta promp-tu pro-pe pro-pin-quis pro-pin-quum pro-pin-quus pro-pius
pro-po-na-mus pro-por-tio-na-le pro-po-si-ta pro-po-si-tae pro-po-si-tam pro-po-si-tas pro-po-si-tis pro-po-sui-mus pro-po-suit prop-ter prop-te-rea pro-vec-to
pro-xi-mam pro-xi-me pue-ris pue-ro punc-ta punc-ti punc-tis punc-to punc-to-rum punc-tum punc-tus pu-tes
qua-dam qua-dra-ti qua-dra-tum quae-cun-que quae-ren-dum quae-re-re quae-ri-mus quae-ri-tur quae-stio quae-stio-ne quae-vis qua-li-bet
qua-lis qua-li-ta-tes qua-m-diu qua-mo-brem quam-quam quam-vis quan-ti-tas quan-ti-ta-te quan-ti-ta-tem quan-ti-ta-tes quan-ti-ta-ti-bus quan-ti-ta-tis
quan-ti-ta-tum qua-re quar-ta quar-ti qua-rum qua-te-nus qua-tuor quem-li-bet quem-nam quen-dam qui-bus qui-bu-sdam
qui-dam qui-dem quip-pe quo-cir-ca quo-dam quo-d-que quod-si quo-niam quo-que quo-rum quo-tien-te quo-tien-tes
ra-ris-si-mo ra-tio ra-tio-ne ra-tio-nes ra-tio-ni-bus ra-tio-num rcen-dum re-ce-dat re-ce-den-te re-ce-den-tis re-ce-dit rec-tan-gu-lis
rec-tan-gu-lum rec-te rec-to rec-to-re re-di-gi re-du-cen-di re-du-ce-re re-duc-ta re-duc-tis re-duc-to re-du-cun-tur re-fe-ren-da
re-fe-ren-do re-fer-re re-fer-ri re-fe-run-tur re-gio-mon-ti re-gu-lae re-lap-sum re-la-tas re-la-tio-ni-bus re-la-tis re-li-quas re-li-qui
re-prae-sen-tan-tur re-prae-sen-tat re-prae-sen-ta-tur re-pu-ta-mus re-spon-dent re-spon-den-tes re-spon-det re-stat re-ve-ra re-ver-sus re-ver-ta-mur ri-che-lot
roe-mer ro-se-n-hain rur-sus sae-pe-nu-me-ro schell-ba-ch scho-lae schroe-ter sci-li-cet se-cans se-can-tes se-ca-re se-ca-ri
se-cat se-cent se-cet sec-tio sec-tio-ne sec-tio-ni-bus sec-tio-nis se-cun-da se-cun-di se-cun-dum se-me-stre se-me-stria
sem-per se-quens se-quen-tes se-qui-tur se-quun-tur se-rie se-rie-bus se-riei se-riem se-ries sex-to si-gni-fi-ca-re
si-gni-fi-ca-tur si-gni-fi-ce-mus si-gni-fi-cen-tur si-gno si-gnum si-mi-lis si-mi-li-ter sim-plex sim-pli-cio-res sim-pli-cis-si-ma si-mus si-ne
sin-gu-la sin-gu-la-rum sin-gu-lis si-nus si-qui-dem si-ta si-tam si-tas sit-ne si-to si-tos si-tum
si-tus si-ve so-lent so-lu-tion sol-ven-da spa-tii spa-tio spa-tium spe-ci-mi-na spec-tant spec-tan-tia spec-tat
sphae-roi-ca sphae-roi-de sphae-roi-des sphae-roi-dis sta-re sta-tuan-tur sta-tue-re sta-tui sta-tui-mus stric-te stu-diis stu-dio
sub-tra-hen-do su-men-dum su-me-re su-mi su-mi-mus sum-ma sum-mam sum-mi su-m-ta su-m-to su-pe-rio-rem su-pe-rio-ri
su-pe-rio-ri-bus su-pe-rio-ris su-pe-rio-rum su-pe-rius su-pra sym-me-triam tac-tio-ne tac-to ta-m-diu ta-men tan-gant tan-ga-tur
tan-gens tan-gen-tem tan-git tan-gi-tur tan-tum tan-tum-mo-do tay-lo-ria-no tell-kam-pf tem-po-ra tem-po-re tem-po-ris tem-pus
te-nea-tur ter-mi-num ter-mi-nus ter-ram ter-ras ter-tia ter-tii te-sti-mo-nio te-sti-mo-nium theo-re-ma theo-re-ma-ta theo-re-ma-te
theo-re-ma-tis the-ses to-ta to-tam to-tum trac-tan-da trac-ta-ri tra-de-rem tran-seun-do trans-for-man-da trans-for-man-tur trans-for-ma-re
trans-for-men-tur trans-for-me-tur tran-sit trian-gu-lum trian-gu-lus tri-go-no-me-tri-cae tri-go-no-me-tri-ca-rum tri-go-no-me-tri-cas ul-ti-ma ul-ti-mo ul-tra una-quae-que
un-de uni-ter uni-ver-sa-les uni-ver-si uni-ver-si-ta-tem uni-ver-sum un-me-ros usi-ta-tas us-que ute-mur uten-dum uti-mur
utrius-que utrum-que va-ca-bam val-de va-lent va-lor va-lo-re va-lo-rem va-lo-res va-lo-ri-bus va-lo-ris va-ria-bi-lem
va-ria-bi-les va-ria-bi-lis va-ria-tio va-ria-tio-nes va-ria-tio-ni ve-ro ver-sa-bi-tur ver-sa-tus via-dri-nae vi-dea-tur vi-de-mus vi-des
vi-di-mus vi-gen-te vim-me-ro vin-di-can-do vin-di-ca-tis vi-ris vi-ro vi-ta vi-tio vo-ca-bam vo-ce-mus vo-cen-tur
vo-lu-mus vo-lun-ta-tem vra-ti-sla-viae xx-vii zo-nae zo-nam}
}
\Drop{cover}{0}{Paul Gordan, Three Short Works, 1862–1875}
\noindent\Series{BILINGUAL READING EDITION}\hfill{\sffamily\small\color{Sea}1862, 1863, 1875}\par
\vspace*{13mm}
\noindent{\LARGE\color{Ink}Paul Gordan}\par
\vskip 5mm
\noindent{\fontsize{31}{36}\selectfont\color{Ink}Three Short Works\par}
\vskip 6mm\Rule\vskip 5mm
\noindent{\large His dissertation on the geodesics of the spheroid, his thesis on the transformation of the theta functions, and his treatise of 1875 on the finite system of covariants of a binary form.\par}
\vskip 8mm
\begingroup
\newcommand{\Choice}[3]{\Go{#1}{\hbox to\linewidth{\hfil\large\sffamily #2\enspace\small PDF p.~\PageFor{#1}\enspace\large\(\longrightarrow\)}}#3}
\newcommand{\WorkChoice}[7]{\par\vskip 12pt\noindent
 \begin{minipage}[t]{.665\linewidth}\raggedright{\fontsize{17}{21}\selectfont\color{Ink}#4\par}\vskip 3pt{\large\itshape\color{Ink}#5\par}\vskip 5pt{\small #6\par}\end{minipage}\hfill
 \begin{minipage}[t]{.315\linewidth}\vskip 2pt\Choice{#1-#2-title}{#3}{\par\vskip 9pt}\Choice{#1-en-title}{English}{\par}\vskip 9pt\hbox to\linewidth{\hfil\Go{#7}{\sffamily\small Contents}}\end{minipage}\par\vskip 12pt\Rule}
\noindent\Series{READ THE TEXTS}\par\vskip 7pt\Rule
\WorkChoice{L}{la}{Latin}{On the Geodesic Line}{\LA{De linea geodetica}, Berlin 1862}{The shortest lines on an oblate spheroid, computed by elliptic functions, with a numerical example for the earth.}{list-1}
\WorkChoice{T}{de}{German}{On the Transformation of the \(\Theta\)-Functions}{\foreignlanguage{ngerman}{Ueber die Transformation der \(\Theta\) Funktionen}, Giessen 1863}{The linear transformation of a theta function, with the constant factor found from Gauss sums. With Gordan's twelve theses.}{list-2}
\WorkChoice{F}{de}{German}{On the System of Forms of Binary Forms}{\foreignlanguage{ngerman}{Über das Formensystem binaerer Formen}, Leipzig 1875}{Every binary form has a finite system of invariants and covariants. The systems of the forms of the first eight degrees.}{list-3}
\endgroup
\vskip 9mm
\noindent\Series{EDITORIAL APPENDIX}\par\vskip 7pt
\noindent\begin{minipage}[t]{.49\linewidth}\large\raggedright
\Go{glossary}{Latin–English glossary}\par\smallskip
\Go{glossary-german}{German–English glossary}\par\smallskip
\Go{symbols}{Notation}\par
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}\large\raggedright
\Go{misprints}{Misprints of the prints}\par\smallskip
\Go{cited}{Works to which Gordan refers}\par\smallskip
\Go{edition}{Texts, sources and credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The numbers in the margin are the pages of the first prints. A page number, a section number or the language name at the head of a page opens the same place in the other language.\par
\end{minipage}
\vskip 5mm\Rule\vskip 4mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\begingroup\renewcommand{\Here}{L-la}\renewcommand{\Other}{L-en}
\Drop{list-1}{0}{Contents}
\Banner{CONTENTS\quad / \quad 1862}{On the Geodesic Line}
\noindent{\color{Ink}\itshape \LA{De linea geodetica. Dissertatio inauguralis. Berlin: Gustav Schade, 1862}.}\par\vskip 5pt\noindent Gordan's doctoral dissertation, written in Latin. It treats the geodesic lines, now called geodesics, of an oblate spheroid. Their length and longitude are elliptic integrals, which Gordan reduces to rapidly convergent series by way of Jacobi's \(\Theta\)-functions. The second variation shows how far such a line is shortest. At the end stands a numerical example, the line through two points of the earth with given latitudes and a given difference of longitude. An essay of his on the same question had won a prize at Breslau in 1861.\par\vskip 12pt
\THead{LATIN}\begingroup
\DRow{title}{}{p.~I–V}{Title page and dedications}
\DRow{c-1}{Cap. I}{p.~1}{[The spheroid: geographic and reduced latitude, length and azimuth of a curve on it, Bessel's dimensions of the earth]}
\DRow{c-2}{Cap. II}{p.~4}{[Equation of the geodesic line; its length and longitude as integrals; the angle \(\varphi\)]}
\DRow{c-3}{Cap. III}{p.~8}{[The periods of extension and of longitude, and their series]}
\DRow{c-4}{Cap. IV}{p.~10}{[The second variation: a geodesic line is shortest as far as its terminus and no farther]}
\DRow{c-5}{Cap. V}{p.~19}{[The four kinds of geodesic lines through a point, and the shortest of all lines between two points]}
\DRow{c-6}{Cap. VI}{p.~23}{[Latitude, azimuth, extension and longitude as elliptic functions and by \(\Theta\)-functions]}
\DRow{c-7}{Cap. VII}{p.~26}{[Computation of the constants from one of them]}
\DRow{c-8}{Cap. VIII}{p.~30}{[Series for the computation of the variables; the point with a given latitude, extension or longitude]}
\DRow{c-9}{Cap. IX}{p.~34}{[The geodesic line through two given points, with an example]}
\DRow{vita}{Vita}{p.~[41]}{Life of the author}
\DRow{theses}{Theses}{p.~[42]}{Four theses}
\par\endgroup\ContentsFoot\clearpage\endgroup
\begingroup\renewcommand{\Here}{T-de}\renewcommand{\Other}{T-en}
\Drop{list-2}{1}{1863. On the Transformation of the Θ-Functions}
\Banner{CONTENTS\quad / \quad 1863}{On the Transformation of the \(\Theta\)-Functions}
\noindent{\color{Ink}\itshape \foreignlanguage{ngerman}{Ueber die Transformation der \(\Theta\) Funktionen. Inauguralabhandlung. Giessen: Wilhelm Keller, 1863}.}\par\vskip 5pt\noindent Gordan submitted this paper at Giessen for the venia legendi, the right to lecture. It finds the most general linear transformation of the \(\Theta\)-function of one variable, \(\Theta(a,b)=\sum_{\alpha=-\infty}^{\infty}e^{a\alpha^2+2ib\alpha}\). The constant factor in it is an eighth root of unity. Gordan determines it by the sums now called quadratic Gauss sums, and in the last sections he finds the value of such a sum from his own formulas. The twelve theses that he defended at the same time follow the paper.\par\vskip 12pt
\THead{GERMAN}\begingroup
\DRow{title}{}{p.~1}{Title page}
\DRow{s-1}{§§ 1, 2}{p.~3}{[The \(\Theta\)-function and its simplest properties]}
\DRow{s-3}{§§ 3, 4}{p.~3}{[A function is determined by its behavior when \(b\) increases by \(\pi\) and by \(ia\)]}
\DRow{s-5}{§§ 5–9}{p.~6}{[The transformation from the modulus \(a\) to the modulus \(\pi^2/a\)]}
\DRow{s-10}{§§ 10–12}{p.~8}{[The general transformation by a continued fraction, found up to a constant factor \(c\) with \(c^8=1\)]}
\DRow{s-13}{§§ 13–16}{p.~11}{[Other forms of the formula; computation of slowly convergent series]}
\DRow{s-17}{§ 17}{p.~13}{[The factor \(c\) when \(\gamma\) is odd]}
\DRow{s-18}{§ 18}{p.~14}{[The factor \(c\) when \(\gamma\) is even]}
\DRow{s-19}{§§ 19–22}{p.~16}{[The value of the Gaussian series \(\varphi(1,\gamma)\)]}
\DRow{theses}{Thesen}{p.~[19]}{Twelve theses, defended on 29 July 1863}
\par\vskip 8pt\noindent{\small The chapters and sections of these two works have no titles in the print. The descriptions in square brackets are ours.}\par
\par\endgroup\ContentsFoot\clearpage\endgroup
\begingroup\renewcommand{\Here}{F-de}\renewcommand{\Other}{F-en}
\Drop{list-3}{1}{1875. On the System of Forms of Binary Forms}
\Banner{CONTENTS\quad / \quad 1875}{On the System of Forms of Binary Forms}
\noindent{\color{Ink}\itshape \foreignlanguage{ngerman}{Über das Formensystem binaerer Formen. Leipzig: B.\,G. Teubner, 1875}.}\par\vskip 5pt\noindent In 1868 Gordan had proved that all invariants and covariants of a binary form can be expressed rationally and integrally by a finite number of them. Here he gives a better proof, which builds up the system by steps. He then sets up the systems of the forms of the first six degrees and delimits those of the seventh and eighth. The last section compares the proof with the earlier ones and sketches how the method carries over to forms with more variables.\par\vskip 12pt
\THead{GERMAN}\begingroup
\DRow{title}{}{p.~I}{Title page}
\TRow{intro}{}{p.~1}{Einleitung}{Introduction}
\TRow{s-1}{§ 1}{p.~2}{Definitionen. Faltungs-Process. Stufe einer Form. Dimension. Rang}{Definitions. The process of convolution. Grade of a form. Dimension. Rank}
\TRow{s-2}{§ 2}{p.~6}{Entwickelungen von Formen mit verschiedenen Reihen von Variabeln}{Expansions of forms with different sets of variables}
\TRow{s-3}{§ 3}{p.~8}{Zurückführung symbolischer Bildungen auf Ueberschiebungen. Relationen zwischen letzteren}{Reduction of symbolic formations to transvectants. Relations between transvectants}
\TRow{s-4}{§ 4}{p.~12}{Von den Formen dritter Ordnung in den Coefficienten}{Forms of the third order in the coefficients}
\TRow{s-5}{§ 5}{p.~14}{Eine Eigenschaft der Formen zweiter Ordnung}{A property of forms of the second order}
\TRow{s-6}{§ 6}{p.~15}{Formensysteme}{Systems of forms}
\TRow{s-7}{§ 7}{p.~18}{Ueberschiebungen zweier Formensysteme}{Transvectants of two systems of forms}
\TRow{s-8}{§ 8}{p.~21}{Reducibilität bei den $(A_\mu)$. Reducirende Factoren}{Reducibility for the $(A_\mu)$. Reducing factors}
\TRow{s-9}{§ 9}{p.~24}{Bildung des Systems von $f$}{Construction of the system of $f$}
\TRow{s-10}{§ 10}{p.~27}{Nähere Untersuchung des aufgestellten Systems}{Closer study of the system just set up}
\par\endgroup\ContentsFoot\clearpage\endgroup
\begingroup\renewcommand{\Here}{F-de}\renewcommand{\Other}{F-en}
\Drop{list-4}{1}{1875. Applications}
\Banner{CONTENTS\quad / \quad 1875}{On the System of Forms of Binary Forms: Applications}
\THead{GERMAN}\begingroup
\TRow{applications}{}{p.~29}{Anwendungen}{Applications}
\TRow{s-11}{§ 11}{p.~29}{Das System von $f=a_x$. Ueberschiebungen desselben mit anderen Systemen}{The system of $f=a_x$. Its transvectants with other systems}
\TRow{s-12}{§ 12}{p.~29}{Entsprechende Untersuchung bei quadratischen Formen}{The corresponding study for quadratic forms}
\TRow{s-13}{§ 13}{p.~31}{Das System von $f=a_x^3$ und einige Relationen zwischen seinen Formen}{The system of $f=a_x^3$ and some relations between its forms}
\TRow{s-14}{§ 14}{p.~33}{Das System von $f=a_x^4$}{The system of $f=a_x^4$}
\TRow{s-15}{§ 15}{p.~34}{Das System von $f=a_x^5$}{The system of $f=a_x^5$}
\TRow{s-16}{§ 16}{p.~34}{Das System von $f=a_x^6$}{The system of $f=a_x^6$}
\TRow{s-17}{§ 17}{p.~38}{Das System von $f=a_x^7$}{The system of $f=a_x^7$}
\TRow{s-18}{§ 18}{p.~45}{Das System von $f=a_x^8$}{The system of $f=a_x^8$}
\TRow{s-19}{§ 19}{p.~45}{Schlussbemerkungen}{Concluding remarks}
\par\endgroup\ContentsFoot\clearpage\endgroup

\pagestyle{reading}
\bookmark[dest=\BookName L-la-title,level=0]{1862. On the Geodesic Line (De linea geodetica)}
\ReadText{L}{la}{en}{Latin}{English}{1862}{AI-transcribed Latin text}{1862_latin}
\ReadText{L}{en}{la}{English}{Latin}{1862}{English AI translation}{1862_english}
\bookmark[dest=\BookName T-de-title,level=0]{1863. On the Transformation of the Θ-Functions}
\ReadText{T}{de}{en}{German}{English}{1863}{AI-transcribed German text}{1863_german}
\ReadText{T}{en}{de}{English}{German}{1863}{English AI translation}{1863_english}
\bookmark[dest=\BookName F-de-title,level=0]{1875. On the System of Forms of Binary Forms}
\ReadText{F}{de}{en}{German}{English}{1875}{AI-transcribed German text}{1875_german}
\ReadText{F}{en}{de}{English}{German}{1875}{English AI translation}{1875_english}
\pagestyle{guide}
\newcommand{\TermHeading}[1]{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{#1 term}English equivalent\hfill
\makebox[.082\linewidth][r]{#1}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\newcommand{\TermRow}[9]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{5pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright\Go{#8-example-#1}{\bfseries\strut#2\strut}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{#9-example-#1}{\itshape\strut#3\strut}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{#8-example-#1}{\PageFor{#8-example-#1}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{#9-example-#1}{\PageFor{#9-example-#1}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent #4\enspace\textcolor{Hairline}{/}\enspace\Go{ref-#5}{[#5] #6}, #7\strut\par\endgroup
\vskip 5pt\Rule\end{minipage}\par\penalty0}
\Drop{glossary}{0}{Latin–English glossary}\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Latin–English glossary}
\noindent Each entry links to an example in both texts. The two numbers on the right are pages of this reader. The line below the terms gives the printed page of the example and a \Go{sources}{work in English} where the concept or the usage is explained; if that work uses another word, it stands in parentheses.

Geodesic lines are now simply called geodesics. Some of Gordan's words have a sense of their own. \emph{\LA{Longitudo}} is the longitude on the earth; for the length of an arc he therefore says \emph{\LA{extensio}}, extension (\Go{L-la-f-3}{p.~3}). \emph{\LA{Exordium}}, origin, is the point where a geodesic line touches the circle \(l_0\) (\Go{L-la-f-5}{p.~5}). A \emph{\LA{punctum conversionis}}, turning point, is any point where it touches this circle or the opposite one (\Go{L-la-f-6}{p.~6}). The \emph{\LA{genera}} are the four kinds of geodesic lines through a point (\Go{L-la-f-19}{p.~19}).\par\medskip\TermHeading{Latin}
\vfill\TermRow{1}{\LA{aequator}}{equator}{p.~1}{1}{Clarke}{p.~103}{L-la}{L-en}
\vfill\TermRow{2}{\LA{Azimut}}{azimuth}{p.~3}{1}{Clarke}{p.~125}{L-la}{L-en}
\vfill\TermRow{3}{\LA{brevissima (linea)}}{shortest (line)}{p.~11}{2}{Bolza}{p.~10 (relative minimum)}{L-la}{L-en}
\vfill\TermRow{4}{\LA{dignitas}}{power}{p.~10}{4}{Chrystal}{p.~148 (power series)}{L-la}{L-en}
\vfill\TermRow{5}{\LA{excentricitas}}{eccentricity}{p.~2}{1}{Clarke}{p.~103}{L-la}{L-en}
\vfill\TermRow{6}{\LA{extensio}}{extension (arc length)}{p.~3}{1}{Clarke}{p.~125 (length of a curve)}{L-la}{L-en}
\vfill\TermRow{7}{\LA{functio \(\Theta\)}}{\(\Theta\)-function}{p.~24}{3}{Cayley}{arts.~200–202, pp.~149–150}{L-la}{L-en}
\vfill\TermRow{8}{\LA{functio elliptica}}{elliptic function}{p.~23}{3}{Cayley}{arts.~18–27, pp.~8–13}{L-la}{L-en}
\vfill\TermRow{9}{\LA{integrale ellipticum}}{elliptic integral}{p.~23}{3}{Cayley}{arts.~1–11, pp.~1–5}{L-la}{L-en}
\vfill\TermRow{10}{\LA{latitudo}}{latitude}{p.~1}{1}{Clarke}{p.~103}{L-la}{L-en}
\vfill\TermRow{11}{\LA{latitudo reducta}}{reduced latitude}{p.~2}{1}{Clarke}{p.~103}{L-la}{L-en}
\vfill\TermRow{12}{\LA{linea geodetica}}{geodesic line; geodesic}{p.~4}{1}{Clarke}{ch.~VI, pp.~124–125}{L-la}{L-en}
\vfill\TermRow{13}{\LA{longitudo}}{longitude}{p.~1}{1}{Clarke}{p.~125}{L-la}{L-en}
\vfill\TermRow{14}{\LA{membrum}}{term}{p.~36}{4}{Chrystal}{p.~114 (terms of a series)}{L-la}{L-en}
\clearpage\TermHeading{Latin}
\vfill\TermRow{15}{\LA{meridianus}}{meridian}{p.~1}{1}{Clarke}{p.~103}{L-la}{L-en}
\vfill\TermRow{16}{\LA{methodus infinite parvorum}}{method of infinitesimals}{p.~[42]}{4}{Chrystal}{\S\,24, p.~92 (infinitely small terms)}{L-la}{L-en}
\vfill\TermRow{17}{\LA{normalis}}{normal}{p.~1}{1}{Clarke}{p.~103}{L-la}{L-en}
\vfill\TermRow{18}{\LA{omnium brevissima}}{shortest of all}{p.~11}{2}{Bolza}{p.~10 (absolute minimum)}{L-la}{L-en}
\vfill\TermRow{19}{\LA{parallelus}}{parallel}{p.~1}{1}{Clarke}{p.~132 (parallel of latitude)}{L-la}{L-en}
\vfill\TermRow{20}{\LA{per se variabilis}}{independent variable}{p.~23}{2}{Bolza}{p.~1}{L-la}{L-en}
\vfill\TermRow{21}{\LA{periodus}}{period}{p.~8}{3}{Cayley}{arts.~26, 27, p.~12}{L-la}{L-en}
\vfill\TermRow{22}{\LA{praecipiter convergens}}{rapidly convergent}{p.~26}{4}{Chrystal}{p.~115}{L-la}{L-en}
\vfill\TermRow{23}{\LA{quadratum integrum}}{complete square}{p.~12}{2}{Bolza}{p.~78}{L-la}{L-en}
\vfill\TermRow{24}{\LA{quantitas minima}}{infinitely small quantity; very small quantity}{p.~16}{4}{Chrystal}{\S\,24, p.~92}{L-la}{L-en}
\vfill\TermRow{25}{\LA{quotiens differentialium}}{derivative}{p.~13}{5}{Forsyth}{p.~14}{L-la}{L-en}
\vfill\TermRow{26}{\LA{series inversa}}{inverted series}{p.~9}{4}{Chrystal}{ch.~XXX, \S\,18, p.~373 (reversion of series)}{L-la}{L-en}
\vfill\TermRow{27}{\LA{sphaerois}}{spheroid}{p.~1}{1}{Clarke}{p.~103 (ellipsoid of revolution)}{L-la}{L-en}
\vfill\TermRow{28}{\LA{terminus}}{terminus}{p.~15}{2}{Bolza}{\S\,15, p.~60 (conjugate point)}{L-la}{L-en}
\vfill\TermRow{29}{\LA{theorema binomicum}}{binomial theorem}{p.~8}{4}{Chrystal}{ch.~XXVII, \S\,1, p.~186}{L-la}{L-en}
\vfill\TermRow{30}{\LA{uniter aptus}}{single-valued}{p.~9}{5}{Forsyth}{p.~15 (uniform)}{L-la}{L-en}
\vfill\TermRow{31}{\LA{variatio}}{variation}{p.~12}{2}{Bolza}{p.~14}{L-la}{L-en}
\vfill\clearpage
\Drop{glossary-german}{0}{German–English glossary}\Banner{EDITORIAL APPENDIX \quad / \quad 1}{German–English glossary}
\noindent This list serves the works of 1863 and 1875; the year in the line below the terms shows which one is meant.

In 1875 Gordan calls the degree of a form in its coefficients \emph{\foreignlanguage{ngerman}{Ordnung}}, order, and its degree in the variables \emph{\foreignlanguage{ngerman}{Grad}}, degree (\Go{F-de-f-3}{p.~3}). English books use the two words the other way round. \emph{\foreignlanguage{ngerman}{Stufe}}, grade, is half the exponent of the highest even power of a bracket factor; Grace and Young call the exponent itself the grade. \emph{\foreignlanguage{ngerman}{Dimension}} and \emph{\foreignlanguage{ngerman}{Rang}}, rank, are numbers that a form receives according to the way in which it is written (pp.~\Go{F-de-f-4}{4}, \Go{F-de-f-6}{6}). A \emph{\foreignlanguage{ngerman}{Hauptform}}, principal form, is one whose symbols count for the rank (\Go{F-de-f-17}{p.~17}). A \emph{\foreignlanguage{ngerman}{volles System}}, full system, expresses all invariants and covariants of a form; a system is \emph{\foreignlanguage{ngerman}{vollständig}}, complete, when it expresses everything that arises from its own forms by convolution (\Go{F-de-f-15}{p.~15}). In 1863 \emph{\foreignlanguage{ngerman}{Modulus}} is the first argument of the \(\Theta\)-function and \emph{\foreignlanguage{ngerman}{Modul}} an absolute value.\par\medskip\TermHeading{German}
\vfill\TermRow{32}{\foreignlanguage{ngerman}{\(\Theta\) Funktion}}{\(\Theta\)-function}{1863, p.~3}{3}{Cayley}{arts.~383–387, pp.~291–297}{T-de}{T-en}
\vfill\TermRow{33}{\foreignlanguage{ngerman}{adjungiren}}{adjoin}{1875, p.~15}{9}{Grace and Young}{\S\,144, p.~169}{F-de}{F-en}
\vfill\TermRow{34}{\foreignlanguage{ngerman}{Aggregat symbolischer Producte}}{aggregate of symbolic products}{1875, p.~3}{9}{Grace and Young}{\S\,17, p.~14}{F-de}{F-en}
\vfill\TermRow{35}{\foreignlanguage{ngerman}{Argument}}{argument}{1863, p.~3}{3}{Cayley}{arts.~32–34, p.~14}{T-de}{T-en}
\vfill\TermRow{36}{\foreignlanguage{ngerman}{biquadratische Form}}{quartic form}{1875, p.~34}{9}{Grace and Young}{\S\,89, p.~91}{F-de}{F-en}
\vfill\TermRow{37}{\foreignlanguage{ngerman}{Combinante}}{combinant}{1875, p.~48}{9}{Grace and Young}{\S\,250, p.~314}{F-de}{F-en}
\vfill\TermRow{38}{\foreignlanguage{ngerman}{Connex}}{connex}{1875, p.~49}{13}{Klein}{\S\,9, at the end}{F-de}{F-en}
\vfill\TermRow{39}{\foreignlanguage{ngerman}{Covariante}}{covariant}{1875, p.~4}{9}{Grace and Young}{\S\,11, p.~8}{F-de}{F-en}
\vfill\TermRow{40}{\foreignlanguage{ngerman}{Differentialquotient}}{derivative}{1875, p.~47}{9}{Grace and Young}{\S\,15, p.~13 (differential coefficient)}{F-de}{F-en}
\vfill\TermRow{41}{\foreignlanguage{ngerman}{diophantische Gleichung}}{Diophantine equation}{1875, p.~49}{9}{Grace and Young}{\S\,96, p.~102}{F-de}{F-en}
\clearpage\TermHeading{German}
\vfill\TermRow{42}{\foreignlanguage{ngerman}{Doppel-Reihe}}{double series}{1863, p.~5}{4}{Chrystal}{ch.~XXVI, \S\,31, p.~171}{T-de}{T-en}
\vfill\TermRow{43}{\foreignlanguage{ngerman}{Ebenen-Coordinaten}}{plane coordinates}{1875, p.~49}{11}{Bôcher}{\S\,34, p.~107}{F-de}{F-en}
\vfill\TermRow{44}{\foreignlanguage{ngerman}{Elementar-Covariante}}{elementary covariant}{1875, p.~7}{9}{Grace and Young}{\S\,52, p.~53 (the transvectants in Gordan's series)}{F-de}{F-en}
\vfill\TermRow{45}{\foreignlanguage{ngerman}{Endlichkeit des Formensystems}}{finiteness of the system of forms}{1875, p.~1}{9}{Grace and Young}{\S\,108, p.~118 (Gordan's theorem)}{F-de}{F-en}
\vfill\TermRow{46}{\foreignlanguage{ngerman}{Faltung}}{convolution}{1875, p.~3}{9}{Grace and Young}{\S\,42, p.~40}{F-de}{F-en}
\vfill\TermRow{47}{\foreignlanguage{ngerman}{Formensystem}}{system of forms}{1875, p.~1}{9}{Grace and Young}{\S\,83, p.~85 (complete systems)}{F-de}{F-en}
\vfill\TermRow{48}{\foreignlanguage{ngerman}{Functionaldeterminante}}{Jacobian}{1875, p.~21}{9}{Grace and Young}{\S\,77, p.~77}{F-de}{F-en}
\vfill\TermRow{49}{\foreignlanguage{ngerman}{ganze Function}}{integral function}{1875, p.~16}{11}{Bôcher}{ch.~I, art.~1, p.~1}{F-de}{F-en}
\vfill\TermRow{50}{\foreignlanguage{ngerman}{ganzzahlig}}{integral, integer}{1863, p.~5}{7}{Mathews}{art.~1, p.~1 (whole numbers, integers)}{T-de}{T-en}
\vfill\TermRow{51}{\foreignlanguage{ngerman}{Gauß'sche Reihe}}{Gaussian series (quadratic Gauss sum)}{1863, p.~14}{7}{Mathews}{art.~184, p.~201 (Gauss's sums)}{T-de}{T-en}
\vfill\TermRow{52}{\foreignlanguage{ngerman}{Geometrie der Lage}}{geometry of position}{1863, p.~[22]}{8}{Reye}{Introduction, p.~1}{T-de}{T-en}
\vfill\TermRow{53}{\foreignlanguage{ngerman}{Glied einer Ueberschiebung}}{term of a transvectant}{1875, p.~5}{9}{Grace and Young}{\S\,49, p.~47}{F-de}{F-en}
\vfill\TermRow{54}{\foreignlanguage{ngerman}{Grad}}{degree (in the variables)}{1875, p.~3}{9}{Grace and Young}{\S\,12, p.~9 (order)}{F-de}{F-en}
\vfill\TermRow{55}{\foreignlanguage{ngerman}{Grundform}}{ground form}{1875, p.~1}{9}{Grace and Young}{\S\,58, p.~61}{F-de}{F-en}
\vfill\TermRow{56}{\foreignlanguage{ngerman}{Hesse'sche Form}}{Hessian form}{1875, p.~45}{9}{Grace and Young}{\S\,3, p.~3; \S\,20, p.~16}{F-de}{F-en}
\vfill\TermRow{57}{\foreignlanguage{ngerman}{identische Covariante}}{identical covariant}{1875, p.~46}{9}{Grace and Young}{p.~255 (identical invariant form)}{F-de}{F-en}
\vfill\TermRow{58}{\foreignlanguage{ngerman}{Invariante}}{invariant}{1875, p.~3}{9}{Grace and Young}{\S\,9, p.~7}{F-de}{F-en}
\clearpage\TermHeading{German}
\vfill\TermRow{59}{\foreignlanguage{ngerman}{irreducibel}}{irreducible}{1875, p.~42}{9}{Grace and Young}{\S\,83, p.~85}{F-de}{F-en}
\vfill\TermRow{60}{\foreignlanguage{ngerman}{Kettenbruch}}{continued fraction}{1863, p.~9}{4}{Chrystal}{ch.~XXXII, \S\,1, p.~423}{T-de}{T-en}
\vfill\TermRow{61}{\foreignlanguage{ngerman}{Klammerfactor}}{bracket factor}{1875, p.~3}{9}{Grace and Young}{\S\,17, p.~14 (factors of the type \((\alpha\beta)\))}{F-de}{F-en}
\vfill\TermRow{62}{\foreignlanguage{ngerman}{linearer Complex}}{linear complex}{1875, p.~46}{9}{Grace and Young}{p.~242}{F-de}{F-en}
\vfill\TermRow{63}{\foreignlanguage{ngerman}{Linien-Coordinaten}}{line coordinates}{1875, p.~47}{9}{Grace and Young}{p.~254}{F-de}{F-en}
\vfill\TermRow{64}{\foreignlanguage{ngerman}{Modul}}{absolute value}{1863, p.~7}{6}{Harkness and Morley}{\S\,2, p.~2}{T-de}{T-en}
\vfill\TermRow{65}{\foreignlanguage{ngerman}{Modulus}}{modulus}{1863, p.~3}{6}{Harkness and Morley}{\S\,224, p.~343 (moduli of a theta-function)}{T-de}{T-en}
\vfill\TermRow{66}{\foreignlanguage{ngerman}{Multiplum}}{multiple}{1863, p.~14}{7}{Mathews}{p.~2}{T-de}{T-en}
\vfill\TermRow{67}{\foreignlanguage{ngerman}{neuere Geometrie}}{newer geometry}{1863, p.~[22]}{8}{Reye}{p.~9 (modern geometry)}{T-de}{T-en}
\vfill\TermRow{68}{\foreignlanguage{ngerman}{niedere Ueberschiebung}}{lower transvectant}{1875, p.~10}{9}{Grace and Young}{\S\,48, p.~46 (transvectants of lower index)}{F-de}{F-en}
\vfill\TermRow{69}{\foreignlanguage{ngerman}{Normalform}}{normal form}{1875, p.~47}{10}{Elliott}{art.~195, p.~260 (canonical form)}{F-de}{F-en}
\vfill\TermRow{70}{\foreignlanguage{ngerman}{Ordnung}}{order (in the coefficients)}{1875, p.~3}{9}{Grace and Young}{\S\,12, p.~9 (degree)}{F-de}{F-en}
\vfill\TermRow{71}{\foreignlanguage{ngerman}{partielle Differentialgleichung}}{partial differential equation}{1863, p.~[21]}{3}{Cayley}{ch.~IX, p.~226}{T-de}{T-en}
\vfill\TermRow{72}{\foreignlanguage{ngerman}{Polare}}{polar}{1875, p.~5}{9}{Grace and Young}{\S\,15, p.~12}{F-de}{F-en}
\vfill\TermRow{73}{\foreignlanguage{ngerman}{Polarenprocess}}{process of polarization}{1875, p.~4}{9}{Grace and Young}{\S\,43, p.~41 (polars)}{F-de}{F-en}
\vfill\TermRow{74}{\foreignlanguage{ngerman}{Punkt-Coordinaten}}{point coordinates}{1875, p.~46}{9}{Grace and Young}{p.~254}{F-de}{F-en}
\vfill\TermRow{75}{\foreignlanguage{ngerman}{reducibel}}{reducible}{1875, p.~21}{9}{Grace and Young}{\S\,98, p.~107}{F-de}{F-en}
\clearpage\TermHeading{German}
\vfill\TermRow{76}{\foreignlanguage{ngerman}{reducirender Factor}}{reducing factor}{1875, p.~22}{9}{Grace and Young}{\S\,97, p.~103 (reducibility)}{F-de}{F-en}
\vfill\TermRow{77}{\foreignlanguage{ngerman}{reeller Theil}}{real part}{1863, p.~3}{6}{Harkness and Morley}{p.~342}{T-de}{T-en}
\vfill\TermRow{78}{\foreignlanguage{ngerman}{Reihe von Variabeln}}{set of variables}{1875, p.~4}{9}{Grace and Young}{\S\,38, p.~36}{F-de}{F-en}
\vfill\TermRow{79}{\foreignlanguage{ngerman}{Reihenentwickelung}}{series expansion}{1875, p.~2}{9}{Grace and Young}{\S\,52, p.~53 (Gordan's series)}{F-de}{F-en}
\vfill\TermRow{80}{\foreignlanguage{ngerman}{simultane Bildung}}{simultaneous formation}{1875, p.~5}{9}{Grace and Young}{\S\,41, p.~40}{F-de}{F-en}
\vfill\TermRow{81}{\foreignlanguage{ngerman}{Stufe}}{grade}{1875, p.~3}{9}{Grace and Young}{\S\,61, p.~62}{F-de}{F-en}
\vfill\TermRow{82}{\foreignlanguage{ngerman}{symbolische Darstellung}}{symbolic representation}{1875, p.~2}{9}{Grace and Young}{\S\,13, p.~9}{F-de}{F-en}
\vfill\TermRow{83}{\foreignlanguage{ngerman}{symbolisches Product}}{symbolic product}{1875, p.~3}{9}{Grace and Young}{\S\,18, p.~14}{F-de}{F-en}
\vfill\TermRow{84}{\foreignlanguage{ngerman}{synektische Funktion}}{synectic function}{1863, p.~3}{5}{Forsyth}{p.~15}{T-de}{T-en}
\vfill\TermRow{85}{\foreignlanguage{ngerman}{ternäre Form}}{ternary form}{1875, p.~46}{9}{Grace and Young}{\S\,199, p.~246}{F-de}{F-en}
\vfill\TermRow{86}{\foreignlanguage{ngerman}{Ueberschiebung}}{transvectant; transvection}{1875, p.~5}{9}{Grace and Young}{\S\,48, p.~46}{F-de}{F-en}
\vfill\TermRow{87}{\foreignlanguage{ngerman}{Unterdeterminante}}{subdeterminant}{1875, p.~46}{12}{Scott}{\S\,1, p.~28 (minor)}{F-de}{F-en}
\vfill\TermRow{88}{\foreignlanguage{ngerman}{Variationsrechnung}}{calculus of variations}{1863, p.~[21]}{2}{Bolza}{ch.~I, p.~1}{T-de}{T-en}
\vfill\TermRow{89}{\foreignlanguage{ngerman}{volles System}}{full system}{1875, p.~15}{9}{Grace and Young}{\S\,83, p.~85 (complete system)}{F-de}{F-en}
\vfill\TermRow{90}{\foreignlanguage{ngerman}{vollständiges System}}{complete system}{1875, p.~15}{9}{Grace and Young}{\S\,101, p.~109}{F-de}{F-en}
\vfill\TermRow{91}{\foreignlanguage{ngerman}{Zahlentheorie}}{theory of numbers}{1863, p.~[21]}{7}{Mathews}{p.~1}{T-de}{T-en}
\vfill\TermRow{92}{\foreignlanguage{ngerman}{zerfallendes Glied}}{decomposable term}{1875, p.~18}{9}{Grace and Young}{\S\,98, p.~107 (reducible term)}{F-de}{F-en}
\vfill\clearpage
\Drop{sources}{0}{References for the glossaries}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{References for the glossaries}
\noindent The numbers after each reference lead back to the entries that cite it.\par\medskip
\newcommand{\RefRow}[3]{\par\addvspace{4.5pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize Entries\enspace #3\strut}}\par\vskip 3.5pt\Rule\end{minipage}\par}

\RefRow{1}{Alexander Ross Clarke, Geodesy, Clarendon Press, Oxford, 1880.\enspace\href{https://archive.org/details/geodesyar00claruoft}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1},\hskip.5em plus.15em\relax \Go{g-2}{2},\hskip.5em plus.15em\relax \Go{g-5}{5},\hskip.5em plus.15em\relax \Go{g-6}{6},\hskip.5em plus.15em\relax \Go{g-10}{10},\hskip.5em plus.15em\relax \Go{g-11}{11},\hskip.5em plus.15em\relax \Go{g-12}{12},\hskip.5em plus.15em\relax \Go{g-13}{13},\hskip.5em plus.15em\relax \Go{g-15}{15},\hskip.5em plus.15em\relax \Go{g-17}{17},\hskip.5em plus.15em\relax \Go{g-19}{19},\hskip.5em plus.15em\relax \Go{g-27}{27}}
\RefRow{2}{Oskar Bolza, Lectures on the Calculus of Variations, Decennial Publications of the University of Chicago, The University of Chicago Press, 1904.\enspace\href{https://archive.org/details/lecturesoncalcul00bolzrich}{\sffamily\footnotesize [Online]}}{\Go{g-3}{3},\hskip.5em plus.15em\relax \Go{g-18}{18},\hskip.5em plus.15em\relax \Go{g-20}{20},\hskip.5em plus.15em\relax \Go{g-23}{23},\hskip.5em plus.15em\relax \Go{g-28}{28},\hskip.5em plus.15em\relax \Go{g-31}{31},\hskip.5em plus.15em\relax \Go{g-88}{88}}
\RefRow{3}{Arthur Cayley, An Elementary Treatise on Elliptic Functions, second edition, George Bell and Sons, London, 1895.\enspace\href{https://archive.org/details/anelementarytre00caylgoog}{\sffamily\footnotesize [Online]}}{\Go{g-7}{7},\hskip.5em plus.15em\relax \Go{g-8}{8},\hskip.5em plus.15em\relax \Go{g-9}{9},\hskip.5em plus.15em\relax \Go{g-21}{21},\hskip.5em plus.15em\relax \Go{g-32}{32},\hskip.5em plus.15em\relax \Go{g-35}{35},\hskip.5em plus.15em\relax \Go{g-71}{71}}
\RefRow{4}{George Chrystal, Algebra, an Elementary Text-Book for the Higher Classes of Secondary Schools and for Colleges, Part~II, second edition, Adam and Charles Black, London, 1906.\enspace\href{https://archive.org/details/algebraelementar02chryuoft}{\sffamily\footnotesize [Online]}}{\Go{g-4}{4},\hskip.5em plus.15em\relax \Go{g-14}{14},\hskip.5em plus.15em\relax \Go{g-16}{16},\hskip.5em plus.15em\relax \Go{g-22}{22},\hskip.5em plus.15em\relax \Go{g-24}{24},\hskip.5em plus.15em\relax \Go{g-26}{26},\hskip.5em plus.15em\relax \Go{g-29}{29},\hskip.5em plus.15em\relax \Go{g-42}{42},\hskip.5em plus.15em\relax \Go{g-60}{60}}
\RefRow{5}{Andrew Russell Forsyth, Theory of Functions of a Complex Variable, Cambridge University Press, 1893.\enspace\href{https://archive.org/details/functcomplexvari00forsrich}{\sffamily\footnotesize [Online]}}{\Go{g-25}{25},\hskip.5em plus.15em\relax \Go{g-30}{30},\hskip.5em plus.15em\relax \Go{g-84}{84}}
\RefRow{6}{James Harkness and Frank Morley, A Treatise on the Theory of Functions, Macmillan, New York and London, 1893.\enspace\href{https://archive.org/details/treatiseontheory00harkrich}{\sffamily\footnotesize [Online]}}{\Go{g-64}{64},\hskip.5em plus.15em\relax \Go{g-65}{65},\hskip.5em plus.15em\relax \Go{g-77}{77}}
\RefRow{7}{George Ballard Mathews, Theory of Numbers, Part~I, Deighton, Bell and Co., Cambridge, 1892.\enspace\href{https://archive.org/details/theoryofnumbersp01math}{\sffamily\footnotesize [Online]}}{\Go{g-50}{50},\hskip.5em plus.15em\relax \Go{g-51}{51},\hskip.5em plus.15em\relax \Go{g-66}{66},\hskip.5em plus.15em\relax \Go{g-91}{91}}
\RefRow{8}{Theodor Reye, Lectures on the Geometry of Position, translated and edited by Thomas F. Holgate, Part~I, Macmillan, New York, 1898.\enspace\href{https://archive.org/details/lectgeomposition00reyerich}{\sffamily\footnotesize [Online]}}{\Go{g-52}{52},\hskip.5em plus.15em\relax \Go{g-67}{67}}
\RefRow{9}{John Hilton Grace and Alfred Young, The Algebra of Invariants, Cambridge University Press, 1903.}{\Go{g-33}{33},\hskip.5em plus.15em\relax \Go{g-34}{34},\hskip.5em plus.15em\relax \Go{g-36}{36},\hskip.5em plus.15em\relax \Go{g-37}{37},\hskip.5em plus.15em\relax \Go{g-39}{39},\hskip.5em plus.15em\relax \Go{g-40}{40},\hskip.5em plus.15em\relax \Go{g-41}{41},\hskip.5em plus.15em\relax \Go{g-44}{44},\hskip.5em plus.15em\relax \Go{g-45}{45},\hskip.5em plus.15em\relax \Go{g-46}{46},\hskip.5em plus.15em\relax \Go{g-47}{47},\hskip.5em plus.15em\relax \Go{g-48}{48},\hskip.5em plus.15em\relax \Go{g-53}{53},\hskip.5em plus.15em\relax \Go{g-54}{54},\hskip.5em plus.15em\relax \Go{g-55}{55},\hskip.5em plus.15em\relax \Go{g-56}{56},\hskip.5em plus.15em\relax \Go{g-57}{57},\hskip.5em plus.15em\relax \Go{g-58}{58},\hskip.5em plus.15em\relax \Go{g-59}{59},\hskip.5em plus.15em\relax \Go{g-61}{61},\hskip.5em plus.15em\relax \Go{g-62}{62},\hskip.5em plus.15em\relax \Go{g-63}{63},\hskip.5em plus.15em\relax \Go{g-68}{68},\hskip.5em plus.15em\relax \Go{g-70}{70},\hskip.5em plus.15em\relax \Go{g-72}{72},\hskip.5em plus.15em\relax \Go{g-73}{73},\hskip.5em plus.15em\relax \Go{g-74}{74},\hskip.5em plus.15em\relax \Go{g-75}{75},\hskip.5em plus.15em\relax \Go{g-76}{76},\hskip.5em plus.15em\relax \Go{g-78}{78},\hskip.5em plus.15em\relax \Go{g-79}{79},\hskip.5em plus.15em\relax \Go{g-80}{80},\hskip.5em plus.15em\relax \Go{g-81}{81},\hskip.5em plus.15em\relax \Go{g-82}{82},\hskip.5em plus.15em\relax \Go{g-83}{83},\hskip.5em plus.15em\relax \Go{g-85}{85},\hskip.5em plus.15em\relax \Go{g-86}{86},\hskip.5em plus.15em\relax \Go{g-89}{89},\hskip.5em plus.15em\relax \Go{g-90}{90},\hskip.5em plus.15em\relax \Go{g-92}{92}}
\RefRow{10}{Edwin Bailey Elliott, An Introduction to the Algebra of Quantics, Clarendon Press, Oxford, 1895.\enspace\href{https://archive.org/details/introductiontoal00elliuoft}{\sffamily\footnotesize [Online]}}{\Go{g-69}{69}}
\RefRow{11}{Maxime Bôcher, Introduction to Higher Algebra, prepared with the co-operation of E.~P.~R. Duval, Macmillan, New York, 1907 (page numbers of the printing of 1915).\enspace\href{https://archive.org/details/introductiontohi00bc}{\sffamily\footnotesize [Online]}}{\Go{g-43}{43},\hskip.5em plus.15em\relax \Go{g-49}{49}}
\RefRow{12}{Robert Forsyth Scott, The Theory of Determinants and their Applications, second edition, revised by G.~B. Mathews, Cambridge University Press, 1904.\enspace\href{https://archive.org/details/theoryofdetermin00scotuoft}{\sffamily\footnotesize [Online]}}{\Go{g-87}{87}}
\RefRow{13}{Felix Klein, A Comparative Review of Recent Researches in Geometry, translated by Mellen Woodman Haskell, Bulletin of the New York Mathematical Society 2 (1893), pp.~215–249.\enspace\href{https://arxiv.org/abs/0807.3161}{\sffamily\footnotesize [Online]}}{\Go{g-38}{38}}
\clearpage
\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent The signs below have the meanings given at the places named. One letter can have different meanings in different sections. The two links beside each sign open the printed page in the original and in the English text. The numbers of formulas stand at the left; the places to which Gordan refers beside a formula stand at the right. Some pages have no number in the print. They are called [41] and [42] (life and theses of 1862) and [19], [21] and [22] (theses of 1863). Low and centred dots, letter-spaced words, italics and bold letters follow the prints.
\newcommand{\UseSymbol}[6]{\par\addvspace{4.5pt}\noindent\begin{minipage}{\linewidth}
\raggedright\noindent{\color{Ink}\large #5}\hfill{\sffamily\small\Go{#1-f-#3}{#4 #3}\quad\Go{#2-en-f-#3}{English #3}}\par\smallskip
#6\par\vskip 3.5pt\Rule\end{minipage}\par}

\Subhead{1862. On the Geodesic Line}
\UseSymbol{L-la}{L}{1}{Latin}{\(a,\ b\)}{The semiaxes of the ellipse whose rotation about \(b\) gives the spheroid; \(a>b\).}
\UseSymbol{L-la}{L}{1}{Latin}{\(B,\ \psi\)}{Latitude and longitude of a point.}
\UseSymbol{L-la}{L}{2}{Latin}{\(l\)}{The reduced latitude, \(a\,\tg l=b\,\tg B\). The circle \(l\) is the parallel with the reduced latitude \(l\).}
\UseSymbol{L-la}{L}{2}{Latin}{\(e,\ \varepsilon\)}{The eccentricity of the meridian and \(\varepsilon=\frac{a-b}{a+b}\).}
\UseSymbol{L-la}{L}{3}{Latin}{\(s,\ T\)}{The length of an arc (extension) and the angle that the curve makes with the meridian (azimuth).}
\UseSymbol{L-la}{L}{3}{Latin}{\(8{,}9122\ldots\)}{Decimal numbers have a comma. A logarithm written with 8 or 9 before the comma has a negative characteristic: 10 is to be subtracted.}
\UseSymbol{L-la}{L}{4}{Latin}{\(\dfrac{d_2x}{dt^2},\ \delta_2\)}{The second derivative, now written \(\frac{d^2x}{dt^2}\), and the second variation (\Go{L-la-f-11}{p.~11}). A lower index 2 also stands for a second power of a differential in the work of 1863.}
\UseSymbol{L-la}{L}{5}{Latin}{\(l_0,\ B_0\)}{Reduced latitude and latitude of the circle that a geodesic line touches. The geodesic line \(l_0\) is the one that touches the circle \(l_0\).}
\UseSymbol{L-la}{L}{6}{Latin}{\(\varphi\)}{The angle defined by \(\sin l_0\cos\varphi=\sin l\). It is 0 at the origin and grows by \(\pi\) from each turning point to the next.}
\UseSymbol{L-la}{L}{7}{Latin}{\(\varkappa,\ \varkappa'\)}{The modulus \(\varkappa=e\sin B_0\) and the complementary modulus \(\varkappa'=\frac{\cos B_0}{\cos l_0}\) of the elliptic integrals.}
\UseSymbol{L-la}{L}{8}{Latin}{\(\Sigma(l_0),\ \Lambda(l_0)\)}{The periods of extension and of longitude: length and longitude of a quarter of the way between two points where the line touches the circle \(l_0\).}
\UseSymbol{L-la}{L}{8}{Latin}{\(o\)}{\(o=\frac14\,\frac{e^2}{1-e^2}\); the same letter is an angle on \Go{L-la-f-32}{p.~32}, \(\cos A\,\tg o=\tg x\).}
\UseSymbol{L-la}{L}{9}{Latin}{\(2m\cdot2m-1\cdot2m-2\)}{A product whose factors stand without brackets, \(2m(2m-1)(2m-2)\).}
\UseSymbol{L-la}{L}{12}{Latin}{\((11),\ (01),\ (00)\)}{The coefficients of \(\delta l'\delta l'\), \(2\,\delta l\,\delta l'\) and \(\delta l\,\delta l\) in the second variation. \((10)\) is the same as \((01)\).}
\UseSymbol{L-la}{L}{12}{Latin}{\(N\)}{The function whose differential completes the second variation to a square. The accents on \(l'\), \(N'\) denote derivatives with respect to \(\psi\).}
\UseSymbol{L-la}{L}{15}{Latin}{\(O(l_t\,\psi_t)\)}{The terminus of a geodesic line, now called the conjugate point.}
\UseSymbol{L-la}{L}{19}{Latin}{\(\omega\)}{The longitude of the point \(A\). On \Go{L-la-f-14}{p.~14} it is a value that a function does not take, on \Go{L-la-f-17}{p.~17} an arbitrary factor.}
\UseSymbol{L-la}{L}{23}{Latin}{\(\operatorname{am}u,\ Su,\ Cu,\ \Delta u\)}{The amplitude of \(u\) and its sine, its cosine and \(\sqrt{1-\varkappa^2\sin^2\varphi}\); now written \(\operatorname{sn}u\), \(\operatorname{cn}u\), \(\operatorname{dn}u\). \(S(v,\varkappa')\) belongs to the modulus \(\varkappa'\).}
\UseSymbol{L-la}{L}{24}{Latin}{\(K,\ E,\ Z,\ \Theta,\ H\)}{The complete integrals of the first and second kind and Jacobi's functions, as in the \emph{Fundamenta nova}. \(E\) and \(J\) are also the two parts of the zone on \Go{L-la-f-22}{p.~22}.}
\UseSymbol{L-la}{L}{25}{Latin}{\(v\)}{A constant belonging to the geodesic line, defined by \(S(v,\varkappa')=\cos l_0\). On \Go{L-la-f-33}{p.~33} it is an auxiliary quantity near 1.}
\UseSymbol{L-la}{L}{26}{Latin}{\(q\)}{Jacobi's \(q\), \(\log q=-\frac{\pi K'}{K}\); for the earth it is less than \(0{,}0004\).}
\UseSymbol{L-la}{L}{28}{Latin}{\(A\)}{The angle defined by \(\sin A\cos\frac{iv\pi}{2K}=1\).}
\UseSymbol{L-la}{L}{30}{Latin}{\(x\)}{\(x=\frac{\pi u}{2K}\), the variable of the series.}
\UseSymbol{L-la}{L}{32}{Latin}{\(\arc(\tg=x)\)}{The angle whose tangent is \(x\); likewise \(\arc(\cos=x)\).}
\UseSymbol{L-la}{L}{35}{Latin}{\(\chi\)}{The integral by which the longitude on the spheroid falls short of the one on a sphere.}
\UseSymbol{L-la}{L}{36}{Latin}{\(l_0',\ l_0''\)}{First and second approximation to \(l_0\).}
\Subhead{1863. On the Transformation of the \(\Theta\)-Functions}
\UseSymbol{T-de}{T}{3}{German}{\(\Theta(a,b)\)}{The series \(\sum e^{a\alpha^2+2ib\alpha}\) over all integers \(\alpha\); \(a\) is the modulus, \(b\) the argument, and the real part of \(a\) is negative.}
\UseSymbol{T-de}{T}{4}{German}{\(\GSum{0}{n-1}{\delta}\)}{The sum over \(\delta\) from 0 to \(n-1\). The letter of summation stands to the right of the sign, below. Products are written in the same way.}
\UseSymbol{T-de}{T}{6}{German}{\(C,\ c\)}{Factors that do not contain \(b\). From \Go{T-de-f-10}{p.~10} on \(c\) is the constant of the transformation, with \(c^8=1\).}
\UseSymbol{T-de}{T}{8}{German}{\(\lambda_m;\ a_m,\ b_m\)}{The numbers of the continued fraction, and the moduli and arguments that arise one after the other.}
\UseSymbol{T-de}{T}{9}{German}{\(\alpha,\ \beta,\ \gamma,\ \delta\)}{The integers of the transformation, \(\alpha\delta-\beta\gamma=1\) and \((\alpha-\beta)(\gamma-\delta)\) odd. In \Go{T-de-s-14}{\S\,14} they are changed to numbers that satisfy only the first condition.}
\UseSymbol{T-de}{T}{9}{German}{\(A\)}{The transformed modulus \(i\pi\,\frac{\alpha a+\beta i\pi}{\gamma a+\delta i\pi}\).}
\UseSymbol{T-de}{T}{9}{German}{\(\varphi(a),\ \psi(a),\ \chi(a)\)}{The factors in the transformation \(\Theta(a,b)=\chi(a)\,e^{b^2\psi(a)}\,\Theta(A,b\,\varphi(a))\).}
\UseSymbol{T-de}{T}{11}{German}{\(\omega,\ \omega_1\)}{\(\omega=\gamma a+\delta i\pi\) and \(\omega_1=\gamma A-\alpha i\pi\), so that \(\omega\omega_1=\pi^2\).}
\UseSymbol{T-de}{T}{13}{German}{\(p,\ \lambda\)}{For odd \(\gamma\), numbers with \(\alpha=2p+\lambda\gamma\).}
\UseSymbol{T-de}{T}{14}{German}{\(\varphi(p,\gamma)\)}{The Gaussian series \(\sum_{\mu=0}^{\gamma-1}e^{\frac{2pi\pi}{\gamma}\mu^2}\), Gauss's own notation.}
\Subhead{1875. On the System of Forms of Binary Forms}
\UseSymbol{F-de}{F}{3}{German}{\(a_x,\ (ab)\)}{The symbolic linear form \(a_1x_1+a_2x_2\) and the bracket factor \(a_1b_2-a_2b_1\). A form of degree \(n\) is \(f=a_x^n=b_x^n=\ldots\)}
\UseSymbol{F-de}{F}{3}{German}{\(Q_\mu\)}{A form of the \(\mu^{\mathrm{th}}\) grade, that is, a symbolic product with a bracket factor to the power \(2\mu\) or higher; also an aggregate of such forms.}
\UseSymbol{F-de}{F}{4}{German}{\(f_{y^k},\ f_{y^kz^\lambda}\)}{Polars of \(f=a_x^n\): \(a_x^{n-k}a_y^k\) and \(a_x^{n-k-\lambda}a_y^ka_z^\lambda\).}
\UseSymbol{F-de}{F}{4}{German}{\((xy)\)}{The determinant \(x_1y_2-x_2y_1\) of two sets of variables.}
\UseSymbol{F-de}{F}{5}{German}{\((f,\varphi)^k\)}{The \(k^{\mathrm{th}}\) transvectant of \(f\) with \(\varphi\). A bracket without an exponent is the first transvectant.}
\UseSymbol{F-de}{F}{7}{German}{\((r,s)^i\)}{The elementary covariant \((rs)^i\,r_x^{m-i}s_x^{n-i}\) of a form \(r_x^m s_y^n\).}
\UseSymbol{F-de}{F}{12}{German}{\(\varepsilon_2,\ \varepsilon_3\)}{0 or 1, according as \(\alpha_2\), \(\alpha_3\) are even or odd.}
\UseSymbol{F-de}{F}{13}{German}{\(\gtrless\)}{Greater or less, that is, different from.}
\UseSymbol{F-de}{F}{15}{German}{\(W\)}{Any form that arises by convolution from products and powers of the forms of a system.}
\UseSymbol{F-de}{F}{16}{German}{\(A_\mu\)}{A system by whose forms all covariants of \(f\) can be expressed up to forms \(Q_{\mu+1}\).}
\UseSymbol{F-de}{F}{16}{German}{\((A_\mu),\ F(A),\ G,\ H\)}{A system by which every \(W\) can be written as \(F(A)+G+H+Q_{\mu+1}\). Here \(F(A)\) is an integral function of its forms, \(G\) has an invariant as a factor, and \(H\) is of lower rank.}
\UseSymbol{F-de}{F}{16}{German}{\(g\)}{The greatest integer contained in \(\frac n2\).}
\UseSymbol{F-de}{F}{17}{German}{\(P,\ (P)\)}{Symbolic products without and with symbols of the principal forms that are missing from a system. On p.~18 and later \(P\) and \(Q\) are products of forms of the two systems to be transvected.}
\UseSymbol{F-de}{F}{18}{German}{\(\Gamma,\ C\)}{The system that arises from two others by transvection, and its forms.}
\UseSymbol{F-de}{F}{24}{German}{\(K_\mu\)}{The form \((ab)^{2\mu}a_x^{n-2\mu}b_x^{n-2\mu}=(f,f)^{2\mu}\).}
\UseSymbol{F-de}{F}{34}{German}{\(K,\ V,\ i,\ j,\ l\)}{For the form of the sixth degree: \(K=(f,f)^4\), \(V=(K,K)^2\), \(i=(K,K)^4\), \(j=\bigl((K,K)^2,K\bigr)^4\), \(l=(f,K)^4\).}
\UseSymbol{F-de}{F}{38}{German}{\(p,\ r,\ \alpha\)}{For the form of the seventh degree: \(p=(K,K)^4\), a quartic form, \(r=(f,K)^5\), a cubic form, and \(\alpha=(p,r)^3\), a linear form.}
\UseSymbol{F-de}{F}{42}{German}{\(\tau\)}{\(\tau=(r,r)^2\), the quadratic covariant of the cubic form \(r\).}
\UseSymbol{F-de}{F}{44}{German}{\(l\)}{For the form of the seventh degree: \(l=(f,f)^6\), a quadratic form.}
\UseSymbol{F-de}{F}{45}{German}{\(L\)}{For the form of the eighth degree: \(L=(f,f)^6\), a quartic form.}
\UseSymbol{F-de}{F}{49}{German}{\(p_{ik}\)}{Line coordinates in space.}
\clearpage
\Drop{misprints}{0}{Misprints of the prints}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints of the prints}
\noindent The Latin and German texts keep the readings of the prints, and the English texts their formulas. This list gives the misprints and slips that were found, with the reading that the context requires. The page number opens the original text. In the English texts a translator's note explains most of them where they occur.\par\medskip
\newcommand{\Mis}[5]{\par\noindent\hangindent=2.6em\hangafter=1\makebox[2.6em][l]{\sffamily\Go{#1-f-#2}{\FolioLabel{#1}{#2}}}\ifstrempty{#3}{}{{\color{Ink}#3:\ }}#4\hskip.5em\relax\textcolor{Ochre}{\(\rightarrow\)}\nobreak\hskip.5em\relax#5\par\vskip 1.8pt}

\Subhead{1862. On the Geodesic Line}\begingroup\footnotesize\setlength\columnsep{20pt}\begin{multicols}{2}\raggedright\relpenalty=50\binoppenalty=100
\Mis{L-la}{1}{\S\,5}{\LA{axi \gq{$a$} utentes}}{\LA{axi \gq{$b$} utentes}}
\Mis{L-la}{4}{\S\,2, third formula, last denominator}{$d^2t$}{$dt^2$}
\Mis{L-la}{5}{second formula}{$(1-e^2\cos l)\,dl^2$}{$(1-e^2\cos^2l)\,dl^2$}
\Mis{L-la}{6}{both integrals, lower limit}{$\int_0^l$}{$\int_{l_0}^l$}
\Mis{L-la}{7}{the two equations for $\varkappa$ and $\varkappa'$}{$B_1$}{$B_0$}
\Mis{L-la}{9}{\S\,4, integration}{intra limites $0$ et $\frac{\pi}{2}$}{intra limites $l_0$ et $\frac{\pi}{2}$}
\Mis{L-la}{10}{first formula, last coefficient}{$\frac{175}{8}o^4$}{$\frac{175}{16}o^4$}
\Mis{L-la}{10}{\S\,5}{\LA{cumputari}}{\LA{computari}}
\Mis{L-la}{10}{\S\,6, numerical values}{$0=0{,}001\;6798\;046\;65$}{$o=0{,}001\;6798\;046\;65$}
\Mis{L-la}{10}{\S\,6, numerical values}{$p=0{,}001\;1755\;897\;26$}{$p=0{,}001\;6755\;897\;37$}
\Mis{L-la}{10}{$\Sigma(l_0)$, recalculated coefficients}{$211\;6291$; $5920$; $20$}{$211\;6308$; $5925$; $22$}
\Mis{L-la}{10}{formula for $\Lambda(l_0)$, factor before the brace}{$\frac{b\pi}{2\cdot10^{12}}$}{$\frac{b\pi}{2a\cdot10^{12}}$}
\Mis{L-la}{10}{$\Lambda(l_0)$, recalculated coefficients}{$335\;1179\;452$; $282\;6309$; $7125$; $22$}{$335\;1179\;475$; $279\;8217$; $7006$; $25$}
\Mis{L-la}{12}{first formula, second line of the numerator}{$[2e^2\cos^4l-2\cos2l]$}{$[2e^2\cos^4l-\cos2l]$, and after it the term $-\cos^4l\,\delta l^2$}
\Mis{L-la}{12}{last formula, denominator}{$\frac{\partial l}{\partial\psi}$}{$\frac{\partial l}{\partial\psi_1}$}
\Mis{L-la}{13}{\S\,7, definition of $\varphi_1$}{$\cos\varphi_1=\sin l,$}{$\cos\varphi_1=\sin l_1$}
\Mis{L-la}{13}{\S\,7, first derivative}{$\frac{dl}{d\psi}$}{$\frac{dl}{d\psi_1}$}
\Mis{L-la}{13}{last formula}{$(11)\cdot1-\sin^2l_0\cos^2\varphi$}{$(11)\cdot(1-\sin^2l_0\cos^2\varphi)$}
\Mis{L-la}{14}{\S\,8, integral}{$\int_{\psi_1}^{\psi_1}d\varphi$}{$\int_{\psi_1}^{\psi_2}d\psi$}
\Mis{L-la}{14}{\S\,9, first formula}{$\frac{d}{d\varphi}$}{$\frac{d}{d\psi}$}
\Mis{L-la}{15}{numbers of the sections}{\S\,9, \S\,11}{\LA{there is no \S\,10}}
\Mis{L-la}{15}{\S\,11, first formula}{$\delta d\,\delta l$}{$\delta l\,\delta l$}
\Mis{L-la}{15}{\S\,11, identity, first term of the second bracket}{$(01)\frac{\partial l}{\partial l_0}\frac{\partial l'}{\partial l_0}$}{$(01)\frac{\partial l}{\partial l_0}\frac{\partial l}{\partial l_0}$}
\Mis{L-la}{15}{\S\,11, identity, lower limit}{$\int_\psi^{\psi_t}$}{$\int_{\psi_1}^{\psi_t}$}
\Mis{L-la}{16}{the first four integrals, lower limit}{$\int_{\psi_t}^{\psi_t}$}{$\int_{\psi_1}^{\psi_t}$}
\Mis{L-la}{16}{\S\,12}{\LA{ad $\psi_1$ posito}}{\LA{ad $\psi$, posito}}
\Mis{L-la}{16}{\S\,12, second value of $\delta l$}{$\frac{dl}{d\psi}$}{$\frac{dl}{d\psi_1}$}
\Mis{L-la}{16}{formula for $U$, second integral}{$\int_{\psi_1}^{\psi_2}$}{$\int_{\psi_2}^{\psi}$}
\Mis{L-la}{17}{\S\,13}{$\psi-\psi$}{$\psi=\psi$}
\Mis{L-la}{18}{first formula after \gq{cap. IV. \S\,7}, last factor}{the two terms with the signs $+$ and $-$}{with the signs $-$ and $+$}
\Mis{L-la}{18}{\S\,13, last formula}{$U=(11)_2\sin^4l_0$}{$U=(11)_2\,\omega^2\sin^4l_0$}
\Mis{L-la}{18}{\S\,14}{\LA{unmeros}}{\LA{numeros}}
\Mis{L-la}{19}{theorem, first inequality}{\LA{index $t$ set too high, like an accent}}{$\psi<\psi_t$}
\Mis{L-la}{19}{Chap.\ V \S\,1}{$A(l,\omega)$}{$A(l_1,\omega)$}
\Mis{L-la}{20}{\S\,3}{$2\Pi$}{$2\pi$}
\Mis{L-la}{20}{\S\,3}{\LA{primo sectione}}{\LA{prima sectione}}
\Mis{L-la}{20}{last formula}{$\omega+4\Lambda(l_0)$; $\omega+8\Lambda(l_0)$}{$\psi_2+4\Lambda(l_0)$; $\psi_2+8\Lambda(l_0)$}
\Mis{L-la}{21}{first formula}{$\omega+4n\Lambda(l_0)-2h\pi$}{$\psi_2+4n\Lambda(l_0)-2h\pi$}
\Mis{L-la}{22}{proof of theorem II}{\LA{promota ad $C$}}{\LA{promoto ad $C$}}
\Mis{L-la}{25}{upper limit}{$\frac{\pi}{2}-l$}{$\frac{\pi}{2}-l_0$}
\Mis{L-la}{25}{fourth line for $\psi$}{$\tfrac12\log$}{$\frac{i}{2}\log$}
\Mis{L-la}{25}{fifth line for $\psi$, twice}{i.\,e.}{\LA{$i\cdot e$ (so set here)}}
\Mis{L-la}{26}{last formula of Chap. VI}{$\sqrt{\varkappa'}\,\frac{\Theta u}{H(u)}$}{$\sqrt{\varkappa}\,\frac{\Theta u}{H(u)}$}
\Mis{L-la}{27}{\S\,4, constants}{$\varkappa$}{$K$}
\Mis{L-la}{27}{the two last formulas for $\log q$}{$\frac{8}{3}$}{$\frac{32}{3}$}
\Mis{L-la}{27}{\S\,4, largest value of $q$}{0{,}0004}{0{,}00042}
\Mis{L-la}{28}{\S\,5, first formula for $E$}{$8q+16q$}{$8q+16q^2$}
\Mis{L-la}{28}{\S\,5}{$\Sigma(l_0$}{$\Sigma(l_0)$}
\Mis{L-la}{29}{fourth formula}{$(l-\varepsilon)$}{$(1-\varepsilon)$}
\Mis{L-la}{29}{\S\,7, three times}{$i\tg\frac{iv\pi}{2K}$}{$\tg\frac{iv\pi}{2K}$}
\Mis{L-la}{29}{\S\,7, second line}{$\cos^2\frac{iv\pi}{K}$}{$\cos^2\frac{iv\pi}{2K}$}
\Mis{L-la}{29}{\S\,7, end of the second line}{$-\cos A\,\{1-4q^2-2q\varepsilon\}$}{$i\cos A\,\{1+4q^2-2q\varepsilon\}$}
\Mis{L-la}{29}{\S\,7, third formula}{$i\,\frac{Siv}{Civ}$}{$-i\,\frac{Siv}{Civ}$}
\Mis{L-la}{29}{\S\,7, fourth formula}{$\sqrt{\varkappa}\cos l_0$}{$\sqrt{\varkappa'}\cos l_0$}
\Mis{L-la}{30}{\S\,9, denominator of the second formula}{$1-2q\cos\dfrac{iv\pi}{K}$}{$1+2q\cos\dfrac{iv\pi}{K}$}
\Mis{L-la}{30}{the denominator after it}{$1+2q-4q\cos^2\dfrac{iv\pi}{2K}$}{$1-2q+4q\cos^2\dfrac{iv\pi}{2K}$}
\Mis{L-la}{30}{next line, first denominator}{$1+2q\sin^2A-2q$}{$(1-2q)\sin^2A+4q$}
\Mis{L-la}{30}{next line, second denominator}{$\dfrac{1-2q\varepsilon}{1-2q}-\varepsilon$}{$\dfrac{1-2q\varepsilon}{1+2q}+\varepsilon$}
\Mis{L-la}{30}{the two results}{$\frac{1-2q}{1-\varepsilon}$}{$\frac{1+2q}{1+\varepsilon}$}
\Mis{L-la}{31}{\S\,4, logarithm}{$\frac{H(iv+K)}{H(iv-K)}$}{$\frac{H(iv+u)}{H(iv-u)}$}
\Mis{L-la}{31}{\S\,4}{\LA{Cap. VI \S\,9}}{\LA{Cap. VII \S\,9}}
\Mis{L-la}{31}{\S\,4, the longitude}{$\frac{1-2q}{1-\varepsilon}$}{$\frac{1+2q}{1+\varepsilon}$}
\Mis{L-la}{32}{question I}{\LA{geodoticae}}{\LA{geodeticae}}
\Mis{L-la}{32}{the two last formulas of the longitude}{$\frac{1-2q}{1-\varepsilon}$}{$\frac{1+2q}{1+\varepsilon}$}
\Mis{L-la}{33}{second formula for $v\sin\frac{\pi s}{\Sigma}$, denominator}{$+2q\sin\frac{\pi s}{\Sigma}\,8qv\sin^2\frac{\pi s}{\Sigma}$}{$-2q\sin\frac{\pi s}{\Sigma}\,8qv\sin\frac{\pi s}{\Sigma}$}
\Mis{L-la}{33}{next formula}{$+16q^2v^2\cdot\sin^2\frac{\pi s}{\Sigma}$}{$-16q^2v\cdot\sin^2\frac{\pi s}{\Sigma}$}
\Mis{L-la}{33}{question III, equation for $x$}{$\frac{1-2q}{1-\varepsilon}$}{$\frac{1+2q}{1+\varepsilon}$}
\Mis{L-la}{34}{question}{$(l_1\,\varphi_1)$}{$(l_1\,\psi_1)$}
\Mis{L-la}{34}{the formulas of the solution}{$\frac{1-2q}{1-\varepsilon}$}{$\frac{1+2q}{1+\varepsilon}$}
\Mis{L-la}{35}{limits of $\varphi_1$ and of $\varphi_2$}{$o$}{$0$}
\Mis{L-la}{35}{integral, and again on p.\,37}{$\int_{l_2}^{l_1}$}{$\int_{l_1}^{l_2}$}
\Mis{L-la}{35}{first formula with $\arc(\cos=\ldots)$, second arc}{the sign $=$ after $\cos$ is missing}{$\cos=\frac{\cos l_0}{\sqrt{\tg^2\varphi_1+\cos^2l_0}}$}
\Mis{L-la}{35}{\gq{vel, cum sit: \ldots}}{the same step is printed twice}{once}
\Mis{L-la}{35}{second time}{$\tg^2\varphi_2^{\,2}$}{$\tg^2\varphi_2$}
\Mis{L-la}{36}{first determinant}{without a right-hand side}{$=0$}
\Mis{L-la}{36}{after the first determinant}{$x=\cot l_0\tg l_2$}{$\cos x=\cot l_0\tg l_2$}
\Mis{L-la}{36}{after the first determinant}{$y=\cot l_0\tg l_1$}{$\cos y=\cot l_0\tg l_1$}
\Mis{L-la}{36}{near the end}{\LA{non modo in $\tg^2l_0$}}{\LA{non modo in $\tg^2l_0''$}}
\Mis{L-la}{37}{}{formulam II}{formulam III}
\Mis{L-la}{37}{}{\LA{itaque.}}{\LA{itaque}}
\Mis{L-la}{38}{}{\LA{complimentum}}{\LA{complementum}}
\Mis{L-la}{39}{first line}{\LA{$l_1$, quantitate minima}}{\LA{$l_0$, quantitate minima}}
\Mis{L-la}{39}{second paragraph}{\LA{differentiae $l_0''$}}{\LA{differentiae $l_0-l_0''$}}
\Mis{L-la}{39}{formula V}{$l_0=l_0''+\frac{t_2-t_1-\psi}{u}$}{$l_0=l_0''-\frac{t_2-t_1-\psi}{u}$}
\Mis{L-la}{39}{formulas VI and VII}{$\frac{1-2q}{1-\varepsilon}$}{$\frac{1+2q}{1+\varepsilon}$}
\Mis{L-la}{39}{numbers of the formulas}{\LA{III., V.}}{there is no formula IV}
\Mis{L-la}{39}{example}{$\varphi_1=149^\circ\,24'\,10''$}{$\varphi_1=149^\circ\,37'\,34''$}
\Mis{L-la}{39}{example}{$\varphi_2=195^\circ\,25'\,33''$}{$\varphi_2=195^\circ\,24'\,38''$}
\Mis{L-la}{39}{example}{$79^\circ\,10'\,10''$}{$79^\circ\,9'\,51''$}
\Mis{L-la}{39}{example}{$l_0''=60^\circ\,26'\,34''$}{$l_0''=60^\circ\,26'\,33''$}
\Mis{L-la}{40}{example}{$B_0''=60^\circ\,31'\,31{,}1''$}{$B_0''=60^\circ\,31'\,30{,}1''$}
\Mis{L-la}{40}{example}{$149^\circ\,38'\,429{,}65''$}{$149^\circ\,38'\,42{,}965''$}
\Mis{L-la}{40}{example}{$x_2=195^\circ\,25'\,10{,}297''$}{$x_2=195^\circ\,25'\,3{,}7''$}
\Mis{L-la}{40}{example}{$t_1=130^\circ\,10'\,28{,}161''$}{$t_1=129^\circ\,49'\,33{,}9''$}
\Mis{L-la}{40}{example}{$t_2=209^\circ\,16'\,47{,}599''$}{$t_2=208^\circ\,54'\,59{,}6''$}
\Mis{L-la}{40}{example}{$t_2-t_1-\psi=59{,}438''$}{$t_2-t_1-\psi=5{,}7''$}
\Mis{L-la}{40}{formulas VI and VII}{$\frac{1-2q}{1-\varepsilon}$}{$\frac{1+2q}{1+\varepsilon}$}
\Mis{L-la}{40}{formula V}{$l_0=l_0''+\frac{t_2-t_1-\psi}{u}$}{$l_0=l_0''-\frac{t_2-t_1-\psi}{u}$}
\Mis{L-la}{40}{example}{$l_0=60^\circ\,26'\,43{,}97''$}{$l_0=60^\circ\,26'\,33{,}1''$}
\Mis{L-la}{41}{Vita}{\LA{vocabam}}{\LA{vacabam}}
\Mis{L-la}{41}{Vita}{\LA{Frankenhein}}{\LA{Frankenheim}}
\end{multicols}\endgroup
\Subhead{1863. On the Transformation of the \(\Theta\)-Functions}\begingroup\footnotesize\setlength\columnsep{20pt}\begin{multicols}{2}\raggedright\relpenalty=50\binoppenalty=100
\Mis{T-de}{3}{formula 2, exponent on the right}{$\frac{-(\phantom{b}+nia)^2}{a}$}{$\frac{-(b+nia)^2}{a}$}
\Mis{T-de}{3}{formula 4}{$\Theta(a+2n\pi,b)$}{$\Theta(a+2n\pi i,b)$}
\Mis{T-de}{3}{formula 5}{$\Theta\left(a+n\pi,b\pm\frac{n\pi}{2}\right)$}{$\Theta\left(a+n\pi i,b\pm\frac{n\pi}{2}\right)$}
\Mis{T-de}{4}{first series of the proof, exponent}{$x_\alpha+\alpha ib$}{$x_\alpha+2\alpha ib$}
\Mis{T-de}{4}{\S\,3, before the last two formulas}{\foreignlanguage{ngerman}{est ist daher gestattet}}{\foreignlanguage{ngerman}{es ist daher gestattet}}
\Mis{T-de}{5}{first of the two identical series, exponent}{$x_\alpha+2iba$}{$x_\alpha+2ib\alpha$}
\Mis{T-de}{6}{formula (1), before the parenthesis}{$C\,e^{\frac{b^2}{a}}\left(\frac{\pi^2}{a},\frac{ib\pi}{a}\right)$}{$C\,e^{\frac{b^2}{a}}\,\Theta\left(\frac{\pi^2}{a},\frac{ib\pi}{a}\right)$}
\Mis{T-de}{6}{\S\,6, long formula, end of the first brace}{$\frac{4\pi^2}{a^2}$}{$\frac{\pi^2}{a^2}$}
\Mis{T-de}{6}{\S\,6, long formula, second brace, first term}{$\left(\frac{-b^2}{a}\right)$}{$\left(\frac{-b^2}{a^2}\right)$}
\Mis{T-de}{6}{\S\,6, long formula, second brace, second term}{$\Theta\left(\frac{\pi}{a},\frac{ib\pi}{a}\right)$}{$\Theta\left(\frac{\pi^2}{a},\frac{ib\pi}{a}\right)$}
\Mis{T-de}{6}{\S\,6, long formula, second brace, last denominator}{$\partial\left(\frac{ib\pi}{a}\right)^2$}{$\partial\left(\frac{\pi^2}{a}\right)$}
\Mis{T-de}{7}{first formula, exponent}{$\frac{-b^2}{a}$}{$\frac{b^2}{a}$}
\Mis{T-de}{7}{\S\,8}{\foreignlanguage{ngerman}{immer mehr und mehr die Einheit}}{\foreignlanguage{ngerman}{immer mehr und mehr der Einheit}}
\Mis{T-de}{7}{\S\,9}{\foreignlanguage{ngerman}{Rosenhein}}{\foreignlanguage{ngerman}{Rosenhain}}
\Mis{T-de}{8}{\S\,10, second pair of values}{$b_2=\frac{ib\pi}{a_1+2\lambda_1i\pi}$}{$b_2=\frac{ib_1\pi}{a_1+2\lambda_1i\pi}$}
\Mis{T-de}{8}{\S\,10, the formula after it}{$\Theta(a,b)=\sqrt{i\,\frac{b_2}{b_1}}\;e^{\frac{b^2}{a_1+2\lambda_1i\pi}}$}{$\Theta(a_1,b_1)=\sqrt{i\,\frac{b_2}{b_1}}\;e^{\frac{b_1^2}{a_1+2\lambda_1i\pi}}$}
\Mis{T-de}{8}{continued fraction for $a_n$, first, third and fourth numerators}{$\pi$, $\pi_2$, $\pi_2$}{$\pi^2$}
\Mis{T-de}{9}{before formula 9}{\foreignlanguage{ngerman}{$\varphi(a)$ und $\psi(a)$}}{\foreignlanguage{ngerman}{$\varphi(a)$ und $\chi(a)$}}
\Mis{T-de}{9}{\S\,12}{\S\,5}{\S\,6}
\Mis{T-de}{9}{\S\,12, first formula}{$\partial b_2$}{$\partial b^2$}
\Mis{T-de}{9}{\S\,12, long formula, end of the first brace}{$\frac{\partial\Theta\left(A,b\varphi(a)\right)}{\partial\left(b\varphi(a)\right)^2}$}{$\frac{\partial^2\Theta\left(A,b\varphi(a)\right)}{\partial\left(b\varphi(a)\right)^2}$}
\Mis{T-de}{9}{\S\,12, long formula, end of the second brace}{$\frac{\partial_2\Theta\left(A,b\varphi(a)\right)}{\partial A}$}{$\frac{\partial\Theta\left(A,b\varphi(a)\right)}{\partial A}$}
\Mis{T-de}{10}{formula (1), beginning of the second line}{the plus sign is missing}{$+\,\frac{\partial\Theta\left(A,b\varphi(a)\right)}{\partial A}$}
\Mis{T-de}{11}{formula 11, first argument on the right}{$\frac{\alpha a+\beta i\pi}{\gamma a+\delta i\pi}$}{$i\pi\,\frac{\alpha a+\beta i\pi}{\gamma a+\delta i\pi}$}
\Mis{T-de}{11}{\S\,14, value of $\beta$}{$+\alpha_1\delta_1(\alpha_1-1)$}{$+\alpha_1\delta_1(\alpha_1-1)+2\beta_1$}
\Mis{T-de}{11}{\S\,14, first value of $\delta$}{$\delta_1+\gamma_1\delta_1(\alpha_1-\beta_1)=$}{$\delta_1+\gamma_1\delta_1(\alpha_1+\beta_1)=$}
\Mis{T-de}{11}{equation at the foot of the page, first argument}{$\gamma_1\delta_1(\alpha_1-\beta_1)i\pi$}{$\gamma_1\delta_1(\alpha_1+\beta_1)i\pi$}
\Mis{T-de}{12}{formula 15, first argument on the right}{$\frac{\omega_1+\alpha i\pi}{\gamma_1}$}{$\frac{\omega_1+\alpha i\pi}{\gamma}$}
\Mis{T-de}{12}{\S\,15}{\foreignlanguage{ngerman}{Crelle Bd.\ 30}}{\foreignlanguage{ngerman}{Crelle Bd.\ 32}}
\Mis{T-de}{12}{formula 17, square root on the right}{$\sqrt{\frac{-\pi}{\pi}}$}{$\sqrt{\frac{-\pi}{\omega}}$}
\Mis{T-de}{13}{\S\,17}{\foreignlanguage{ngerman}{Uutersuchung}}{\foreignlanguage{ngerman}{Untersuchung}}
\Mis{T-de}{13}{the summed equation, second line, exponent}{$\frac{\omega}{\gamma}t^2$}{$\frac{\omega_1}{\gamma}t^2$}
\Mis{T-de}{14}{after the sum on the left-hand side}{\foreignlanguage{ngerman}{Wertke}}{\foreignlanguage{ngerman}{Werthe}}
\Mis{T-de}{14}{the formula after “oder”, last argument}{$\frac{\omega}{\gamma}$}{$\frac{\omega_1}{\gamma}$}
\Mis{T-de}{14}{formula 18}{$\varphi(2\alpha,g)$}{$\varphi(2\alpha,\gamma)$}
\Mis{T-de}{15}{first formula, square root on the right}{$\sqrt{\frac{-\pi}{\gamma}}$}{$\sqrt{\frac{-\pi}{\omega}}$}
\Mis{T-de}{16}{the two lines before formula 19, first line}{$=c\,\varphi(\alpha,2\gamma)\,e^{\frac{\pi}{4}}$}{$=c\,\varphi(\alpha,2\gamma)\,\sqrt{\gamma}\;e^{\frac{\pi}{4}}\,\Theta(-\pi,0)$}
\Mis{T-de}{16}{the two lines before formula 19, second line}{$2\sqrt{\gamma}\;{}^{\gamma\frac{i\pi}{4}(2\beta+2-\delta)}$}{$2\sqrt{\gamma}\;e^{\gamma\frac{i\pi}{4}(2\beta+2-\delta)}$}
\Mis{T-de}{16}{formula 19, on the right}{the factor of formula 16 is missing}{$e^{\frac{\gamma b^2}{\gamma a+\delta i\pi}}$}
\Mis{T-de}{16}{\S\,20, formula (1), last fraction}{$\frac{2-i\pi}{\gamma-\delta i}$}{$\frac{2-i}{\gamma-\delta i}$}
\Mis{T-de}{17}{formula 20, exponent}{$\frac{i\pi}{\gamma}(\gamma^2-2\gamma-3)$}{$\frac{i\pi}{8}(\gamma^2-2\gamma-3)$}
\Mis{T-de}{17}{\S\,21}{\foreignlanguage{ngerman}{die Funktionen $f(x)$}}{\foreignlanguage{ngerman}{die Funktion $f(x)$}}
\Mis{T-de}{17}{\S\,21}{\foreignlanguage{ngerman}{die Varieble}}{\foreignlanguage{ngerman}{die Variable}}
\Mis{T-de}{18}{\S\,22, second line, first and last root}{$\sqrt{\sqrt{2}\;e^{\tfrac{i\pi}{4}}}$; $\sqrt{\frac{e^{\tfrac{i\pi}{4}}}{\sqrt{2}}}$}{the two interchanged; the product is the same}
\Mis{T-de}{22}{number of the sixth thesis}{VI}{VI.}
\Mis{T-de}{22}{sixth thesis}{\foreignlanguage{ngerman}{der Variationsrechnung der partiellen Differentialgleichungen}}{\foreignlanguage{ngerman}{der Variationsrechnung, der partiellen Differentialgleichungen}}
\end{multicols}\endgroup
\Subhead{1875. On the System of Forms of Binary Forms}\begingroup\footnotesize\setlength\columnsep{20pt}\begin{multicols}{2}\raggedright\relpenalty=50\binoppenalty=100
\Mis{F-de}{1}{first paragraph}{\foreignlanguage{ngerman}{Mathematische Annalen Bd. 3}}{\foreignlanguage{ngerman}{Mathematische Annalen Bd. 2}}
\Mis{F-de}{2}{survey of the contents}{\foreignlanguage{ngerman}{In \S\,5 beginnt}}{\foreignlanguage{ngerman}{In \S\,6 beginnt}}
\Mis{F-de}{2}{survey of the contents}{\foreignlanguage{ngerman}{in \S\,6, 7 wird}}{\foreignlanguage{ngerman}{in \S\,7, 8 wird}}
\Mis{F-de}{2}{survey of the contents}{\foreignlanguage{ngerman}{in \S\,8 nahezu}}{\foreignlanguage{ngerman}{in \S\,9 nahezu}}
\Mis{F-de}{4}{first formula}{$b^{xn}$}{$b_x^n$}
\Mis{F-de}{4}{after the polars}{$f(x+\varrho y+\varrho z)$}{$f(x+\varrho y+\sigma z)$}
\Mis{F-de}{5}{the $k^{\mathrm{th}}$ polar}{$f_y^k$}{$f_{y^k}$}
\Mis{F-de}{5}{last formula, denominator}{$\binom{l}{k}\binom{m}{k}$}{$k!\,\binom{l}{k}\binom{m}{k}$}
\Mis{F-de}{7}{formula of the note}{$\sum_k\frac{\binom{m-i}{k}\binom{n-i}{k}}{\binom{m+n-2i}{k}}$}{$\sum_k(-1)^k\,\frac{\binom{m-i}{k}\binom{n-i}{k}}{\binom{m+n-2i}{k}}$}
\Mis{F-de}{9}{first formula}{$r_{2,x}\cdot r_{m-r,x}$; $s_{2,x}\cdot s_{n-r,x}$}{$r_{2,x}\ldots r_{m-r,x}$; $s_{2,x}\ldots s_{n-r,x}$}
\Mis{F-de}{10}{formulas (II$_{\mathrm a}$) and (II$_{\mathrm b}$), on the right}{$\bigl((r_1,r_2)^{i+,k}\;r_3\bigr)$}{$\bigl((r_1,r_2)^{i+k},r_3\bigr)$}
\Mis{F-de}{11}{the two factors before formula (III)}{$(-1)^{n+\mu}$; $(-1)^{n-\mu}$}{$(-1)^\mu$; $1$}
\Mis{F-de}{11}{after formula (III), first case}{$\alpha_2=n_2-k$}{$\alpha_2=n_1-k$}
\Mis{F-de}{11}{last sentence, outer exponent on the right}{$\bigl((r_1,r_3)^{\alpha_2},r_2\bigr)^{\alpha_3}$}{$\bigl((r_1,r_3)^{\alpha_2},r_2\bigr)^{\alpha_1+\alpha_3}$}
\Mis{F-de}{12}{formula (IV), numerator on the left}{$\binom{\alpha_3}{2k+\varepsilon_3}$}{$\binom{\alpha_2}{2k+\varepsilon_3}$}
\Mis{F-de}{12}{formula (IV), numerator on the right}{$\binom{\alpha_2}{2k+\varepsilon_2}$}{$\binom{\alpha_3}{2k+\varepsilon_2}$}
\Mis{F-de}{12}{last formula}{$\varrho=\alpha_1+\alpha_2=\varepsilon_3$}{$\varrho=\alpha_1+\alpha_2-\varepsilon_3$}
\Mis{F-de}{13}{second case}{\foreignlanguage{ngerman}{und $u$ ist}}{\foreignlanguage{ngerman}{und $U$ ist}}
\Mis{F-de}{13}{third case, second expression for the factor}{$\frac12(\mu-\alpha_1-\alpha_3)$}{$\frac12(n-\alpha_1-\alpha_3)$}
\Mis{F-de}{13}{third case}{the sign $\gtrless$ is only half printed}{$n-\varrho\gtrless2$}
\Mis{F-de}{13}{fourth case, numerator}{$\alpha_2(n\,\alpha_1-\alpha_3)$}{$\alpha_2(n-\alpha_1-\alpha_3)$}
\Mis{F-de}{14}{first line}{\foreignlanguage{ngerman}{$f=\alpha_x^3$ oder $=\alpha_x^7$}}{\foreignlanguage{ngerman}{$f=a_x^3$ oder $=a_x^7$}}
\Mis{F-de}{14}{the polarized formula, last index}{$b_{yr-1}$}{$b_{y_{r-1}}$}
\Mis{F-de}{17}{reduction of the $Q_\mu$}{\foreignlanguage{ngerman}{es ist nach \S\,4 gestattet}}{\foreignlanguage{ngerman}{es ist nach \S\,5 gestattet}}
\Mis{F-de}{17}{reduction of the $Q_\mu$}{\foreignlanguage{ngerman}{des Factors $(ab)^\mu$}}{\foreignlanguage{ngerman}{des Factors $(ab)^{2\mu}$}}
\Mis{F-de}{18}{first formula}{$P=F(A)+F+\Sigma P_i$}{$P=F(A)+G+\Sigma P_i$}
\Mis{F-de}{19}{after the two relations}{\foreignlanguage{ngerman}{die $l$, $m$, $\lambda$, $\mu$, $r$}}{\foreignlanguage{ngerman}{die $\alpha$, $\beta$, $\lambda$, $\mu$, $r$}}
\Mis{F-de}{20}{first theorem}{\foreignlanguage{ngerman}{ensteht}}{\foreignlanguage{ngerman}{entsteht}}
\Mis{F-de}{20}{after the formulas for $L$ and $M$}{\foreignlanguage{ngerman}{Producte der $A$ resp. $P$}}{\foreignlanguage{ngerman}{Producte der $A$ resp. $B$}}
\Mis{F-de}{21}{theorem on Jacobians}{Functianaldeterminante}{Functionaldeterminante}
\Mis{F-de}{22}{the first two series}{$\bigl((\varphi,\psi)^i,\vartheta\bigr)^{2-i}$; $\bigl((\psi,\varphi)^i,\vartheta\bigr)^{2-i}$}{$\bigl((\psi,\varphi)^i,\vartheta\bigr)^{2-i}$; $\bigl((\varphi,\psi)^i,\vartheta\bigr)^{2-i}$}
\Mis{F-de}{22}{third formula}{$=2\,\bigl((\varphi,\psi),\vartheta\bigr)$}{$=-2\,\bigl((\varphi,\psi),\vartheta\bigr)$}
\Mis{F-de}{22}{fourth formula, signs on the right}{$\frac{\varphi}{2}\,(\psi,\vartheta)^2-\frac{\psi}{2}\,(\varphi,\vartheta)^2-\frac12$}{$-\frac{\varphi}{2}\,(\psi,\vartheta)^2+\frac{\psi}{2}\,(\varphi,\vartheta)^2+\frac12$}
\Mis{F-de}{22}{the invariants}{$j\cdot j_1,\ldots$}{$j,\;j_1,\ldots$}
\Mis{F-de}{23}{$U_2$}{$(\varphi,\varphi)^{2+r}$; $2r+1<m$}{$(\varphi,\varphi)^{2+\nu}$; $\nu+r+1<m$}
\Mis{F-de}{23}{$U_3$, conditions}{$2\lambda+r+1\leqq n$; $\varrho+r-2<n$}{$2\lambda+r+1\leqq m$; $\varrho+r\leqq n$}
\Mis{F-de}{23}{$V$}{$(\varphi,\psi)^{m-r+1}$}{$(\varphi,\varphi)^{m-r+1}$}
\Mis{F-de}{23}{the symbolic product after $V$}{$\varphi_{1,x}^{m-r+1}$}{$\varphi_{1,x}^{m-2}$}
\Mis{F-de}{24}{\S\,9, first paragraph}{$A_1,\ldots Ag$}{$A_1,\ldots A_g$}
\Mis{F-de}{24}{the main task}{\foreignlanguage{ngerman}{$\mu+1\leqq\frac{n}{2}$ oder $>\frac{n}{2}$}}{\foreignlanguage{ngerman}{$\mu+1\leqq\frac{n}{4}$ oder $>\frac{n}{4}$}}
\Mis{F-de}{24}{the main task}{\foreignlanguage{ngerman}{znnächst}}{\foreignlanguage{ngerman}{zunächst}}
\Mis{F-de}{24}{last lines}{\foreignlanguage{ngerman}{auf $f$ selbst gebildet}}{\foreignlanguage{ngerman}{aus $f$ selbst gebildet}}
\Mis{F-de}{25}{second paragraph}{\foreignlanguage{ngerman}{Nach \S\,3 sind}}{\foreignlanguage{ngerman}{Nach \S\,4 sind}}
\Mis{F-de}{25}{second paragraph}{$(f_1K_1)^{2+r}$}{$(f,K_1)^{2+r}$}
\Mis{F-de}{25}{the systems to be used}{the sign $\leqq$ is upside down}{$\mu\leqq\frac{n}{4}$}
\Mis{F-de}{26}{last lines}{\foreignlanguage{ngerman}{be- betrachteten}}{\foreignlanguage{ngerman}{betrachteten}}
\Mis{F-de}{26}{first paragraph, twice}{$(kk)^{2\mu-2}$}{$(kk_1)^{2\mu-2}$}
\Mis{F-de}{27}{first line}{\foreignlanguage{ngerman}{von niederem Grade von $f$}}{\foreignlanguage{ngerman}{von niederem Grade als $f$}}
\Mis{F-de}{27}{\S\,10, $A_1$, third form}{$f,\quad(f,f)^2,\quad\bigl((f,f)^2,f\bigr)^4$}{$f,\quad(f,f)^2,\quad\bigl((f,f)^2,f\bigr)$}
\Mis{F-de}{27}{formula for $j$}{an opening parenthesis is missing}{$j=\bigl((f,f)^2,f\bigr)^4$}
\Mis{F-de}{28}{first line}{\foreignlanguage{ngerman}{bei denen $r\leqq$ ist}}{\foreignlanguage{ngerman}{bei denen $r\leqq2$ ist}}
\Mis{F-de}{28}{second sentence}{\foreignlanguage{ngerman}{$r>1$ und $Q$ eine}}{\foreignlanguage{ngerman}{$r>1$ und $P$ eine}}
\Mis{F-de}{28}{last lines}{\foreignlanguage{ngerman}{uur bez.}}{\foreignlanguage{ngerman}{nur bez.}}
\Mis{F-de}{29}{\S\,11, the system of other forms}{$A_1,A_2,\ldots Ar$}{$A_1,A_2,\ldots A_r$}
\Mis{F-de}{30}{condition on the degrees}{\foreignlanguage{ngerman}{wenn der Grad von $A_l$ grösser}}{\foreignlanguage{ngerman}{wenn der Grad von $A_i$ grösser}}
\Mis{F-de}{30}{second transvectant}{$f^{2\tau-1}$}{$f^{\tau-1}$}
\Mis{F-de}{30}{formula for $\varphi_x^2(a\psi)^2$}{$\bigl((a_x(\varphi\psi)-\psi_x(\varphi a)\bigr)^2$}{$\bigl(a_x(\varphi\psi)-\psi_x(\varphi a)\bigr)^2$}
\Mis{F-de}{32}{the table}{the column for formula 5 is missing}{$f,\tau,\varphi$ and $0,\varrho,0$}
\Mis{F-de}{32}{formula 1}{$\sum_k$; $\bigl((f,f)^{2i}\cdot f\bigr)^{2-2i}$}{$\sum_i$; $\bigl((f,f)^{2i},f\bigr)^{2-2i}$}
\Mis{F-de}{32}{formula 3}{$(f,\tau)^{i+i}$}{$(f,\tau)^{1+i}$}
\Mis{F-de}{33}{formula 7, second sum}{the index of summation is missing}{$\sum_i$}
\Mis{F-de}{33}{\S\,14, last form}{$\bigl((f\;f)^2,f\bigr)^4$}{$\bigl((f,f)^2,f\bigr)^4$}
\Mis{F-de}{34}{\S\,15}{\foreignlanguage{ngerman}{beizuhalten}}{\foreignlanguage{ngerman}{beizubehalten}}
\Mis{F-de}{34}{\S\,15, last row of the 23 forms}{the comma after the first form is missing}{$\Bigl(\bigl((f,f)^2,f\bigr),i^5\Bigr)^9,$}
\Mis{F-de}{34}{\S\,16, $A_1$}{$\bigl((f,f^2)^2,f\bigr)$}{$\bigl((f,f)^2,f\bigr)$}
\Mis{F-de}{34}{\S\,16, last form of $B$}{$\bigl((K,K)^2,K\bigr)^2=j$}{$\bigl((K,K)^2,K\bigr)^4=j$}
\Mis{F-de}{35}{further reducing factors}{\foreignlanguage{ngerman}{reducirendeFactoren}}{\foreignlanguage{ngerman}{reducirende Factoren}}
\Mis{F-de}{35}{the first formula after the table, on the left}{$\sum_k$}{$\sum_i$}
\Mis{F-de}{36}{the three transvectants with $l$}{$\bigl((ff)^2,f\bigr)$}{$\bigl((f,f)^2,f\bigr)$}
\Mis{F-de}{36}{after them}{\foreignlanguage{ngerman}{das System $V$}}{\foreignlanguage{ngerman}{das System $\Delta$}}
\Mis{F-de}{37}{subclasses 4 and 5 of $U_1$}{$\Bigl(\bigl((f,f)^2,f\bigr),k\Bigr)$; $\bigl((f,f)^2,k\bigr)$}{$\Bigl(\bigl((f,f)^2,f\bigr),K\Bigr)$; $\bigl((f,f)^2,K\bigr)$}
\Mis{F-de}{38}{after the first formula}{$(k,l^2)^4$}{$(K,l^2)^4$}
\Mis{F-de}{38}{list of the 25 forms}{$(KV)$}{$(K,V)$}
\Mis{F-de}{38}{\S\,17, first sentence}{\foreignlanguage{ngerman}{sollen, ähnlich wie soeben}}{\foreignlanguage{ngerman}{sollen wir, ähnlich wie soeben}}
\Mis{F-de}{38}{after the two new principal forms}{$f$, $K_1$ $K_2=(f,f)^4$}{$f$, $K_1$, $K_2=(f,f)^4$}
\Mis{F-de}{39}{last of the 11 factors}{$(kr)(kr_1)(rr_1)^2$}{$(kr)(kr_1)(r_1r_2)^2$}
\Mis{F-de}{39}{fifth formula, outer exponent on the left}{$\bigl((K,f)^{4+i},K\bigr)^{2-i}$}{$\bigl((K,f)^{4+i},K\bigr)^{1-i}$}
\Mis{F-de}{39}{fifth formula, on the left}{$\bigl((K,f)^{4+i}\;K,\bigr)$}{$\bigl((K,f)^{4+i},K\bigr)$}
\Mis{F-de}{39}{fifth formula, on the right}{$(K,K)^{2+2i},f\bigr)$}{$\bigl((K,K)^{2+2i},f\bigr)$}
\Mis{F-de}{40}{first formula}{$\bigl((k,k)^4,p\bigr)^4=\bigl((k,p)^2,k\bigr)^6$}{$\bigl((K,K)^4,p\bigr)^4=\bigl((K,p)^2,K\bigr)^6$}
\Mis{F-de}{40}{formula for $(r\cdot\tau,\varphi)^\varrho$}{$\frac85\,\tau$}{$\frac35\,\tau$}
\Mis{F-de}{40}{formula for $(\varphi,\tau)^2$, signs on the right}{$2\,\bigl(r,(r,\varphi)^2\bigr)^2+2\,\frac{m-3}{m-1}$}{$-2\,\bigl(r,(r,\varphi)^2\bigr)^2-2\,\frac{m-3}{m-1}$}
\Mis{F-de}{40}{formula for $(\varphi,\tau)^2$, last term}{$\bigl((r,(\varphi,r)^3\bigr)$}{$\bigl(r,(\varphi,r)^3\bigr)$}
\Mis{F-de}{40}{formula 1}{$\frac32\,(K,K)^2$}{$-\frac52\,(K,K)^2$}
\Mis{F-de}{41}{formula 18}{$-\frac25\,(r,\alpha)$}{$-\frac23\,(r,\alpha)$}
\Mis{F-de}{41}{formula 24, last term}{$+\frac{6}{25}\,r\cdot(\tau,\varphi)+Q_3$}{$-\frac{6}{25}\,r\cdot(\tau,\varphi)+Q_3$}
\Mis{F-de}{41}{formula 25, last term}{$+\frac{6}{25}\,r\cdot(\tau,\varphi)^2$}{$-\frac{6}{25}\,r\cdot(\tau,\varphi)^2$}
\Mis{F-de}{41}{formula 25}{$(r\varphi)^2$}{$(r,\varphi)^2$}
\Mis{F-de}{41}{after the formulas}{$(f,k)^{3+r}$}{$(f,K)^{3+r}$}
\Mis{F-de}{41}{last line but one}{\foreignlanguage{ngerman}{redueibel}}{\foreignlanguage{ngerman}{reducibel}}
\Mis{F-de}{41}{last sentence}{$\bigl(k,(r,\tau)^2\bigr)^r$}{$\bigl(K,(r,\tau)^2\bigr)^r$}
\Mis{F-de}{42}{after $B_2$}{\foreignlanguage{ngerman}{zunächt}}{\foreignlanguage{ngerman}{zunächst}}
\Mis{F-de}{43}{first class, last factor}{$(kr)(kr_1)(rr_1)^2$}{$(kr)(kr_1)(r_1r_2)^2$}
\Mis{F-de}{43}{third class}{\foreignlanguage{ngerman}{oder $(r,\tau)$ und $Q$ gleich}}{\foreignlanguage{ngerman}{oder $(r,\tau)$ oder $Q$ gleich}}
\Mis{F-de}{43}{third class}{$\frac32\,(K,K)^2=(f,r)+Q_3$}{$-\frac52\,(K,K)^2=(f,r)+Q_3$}
\Mis{F-de}{43}{fourth class, first factor}{$(ak)^2(ak_1)^2$}{$(ak)^2(kk_1)^2$}
\Mis{F-de}{43}{fourth class}{\foreignlanguage{ngerman}{Die Form $\bigl((r,\tau),K\bigr)$ ist}}{\foreignlanguage{ngerman}{Die Form $\bigl((r,\tau),K\bigr)^2$ ist}}
\Mis{F-de}{43}{the system $B_3$}{\foreignlanguage{ngerman}{aus folgenden 20 Formen}}{\foreignlanguage{ngerman}{aus folgenden 21 Formen}}
\Mis{F-de}{44}{first line}{\foreignlanguage{ngerman}{von Formen $P$ und $B_3$}}{\foreignlanguage{ngerman}{von Formen $P$ von $B_3$}}
\Mis{F-de}{44}{second group of reducible forms}{$(K,\varphi)$}{$(K,p)$}
\Mis{F-de}{44}{list of the 29 forms}{$(KK)^2$}{$(K,K)^2$}
\Mis{F-de}{44}{list of the 29 forms, last row}{the semicolon after $(p,\alpha)$ is missing}{$(p,\alpha);$}
\Mis{F-de}{44}{the last system, and I., II., III.}{\foreignlanguage{ngerman}{den Formen von $\Gamma$ und $B$; Formen von $\Gamma$ selbst; Form von $\Gamma$; Formen von $\Gamma$ sind}}{\foreignlanguage{ngerman}{$A_2$ in place of $\Gamma$}}
\Mis{F-de}{44}{III.}{$(P_iP_2,l^\varrho)^{2\varrho}$}{$(P_1P_2,l^\varrho)^{2\varrho}$}
\Mis{F-de}{45}{fourth form of $B$}{$\bigl((L,L)^2,L\bigr),\;\;\bigl((L,L)^2,L\bigr),$}{$\bigl((L,L)^2,L\bigr),\;\;\bigl((L,L)^2,L\bigr)^4,$}
\Mis{F-de}{45}{\S\,19, second paragraph}{\foreignlanguage{ngerman}{bisjetzt}}{\foreignlanguage{ngerman}{bis jetzt}}
\Mis{F-de}{45}{\S\,18}{\foreignlanguage{ngerman}{das $(A_2)$ (vergl.}}{\foreignlanguage{ngerman}{das $A_2$ (vergl.}}
\Mis{F-de}{48}{historical remarks}{\foreignlanguage{ngerman}{Mathemat. Annalen Bd. 3}}{\foreignlanguage{ngerman}{Mathemat. Annalen Bd. 5}}
\Mis{F-de}{48}{note}{\foreignlanguage{ngerman}{Mann kann}}{\foreignlanguage{ngerman}{Man kann}}
\Mis{F-de}{49}{first line}{Bd. 19}{Bd. 17}
\Mis{F-de}{49}{first differential relation, last term}{$\frac{d^2}{dy_4\,du_4}$}{$\frac{d^2}{dx_4\,du_4}$}
\Mis{F-de}{50}{third paragraph}{$n^{\mathrm{tem}}$}{$n^{\mathrm{ten}}$}
\end{multicols}\endgroup
\clearpage
\Drop{cited}{0}{Works to which Gordan refers}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Works to which Gordan refers}
\noindent The page numbers open the places in the English text.\par
\newcommand{\CitedWork}[2]{\par\addvspace{4pt}\noindent\begin{minipage}{\linewidth}\raggedright\small\strut#2\par\vskip 1pt{\sffamily\footnotesize #1\strut}\par\vskip 2pt\Rule\end{minipage}\par}

\Subhead{1862. On the Geodesic Line}\begingroup\small\raggedright
\CitedWork{p.~\Go{L-en-f-3}{\FolioLabel{L-en}{3}}}{Friedrich Wilhelm Bessel, Ueber einen Fehler in der Berechnung der französischen Gradmessung und seinen Einfluß auf die Bestimmung der Figur der Erde, Astronomische Nachrichten 19 (1841), cols.~97–116. Gordan names only the author; his values of \(a\) and \(b\) are the ones of this paper.\enspace\href{https://zenodo.org/record/1424607}{\sffamily\footnotesize [Online]}}
\CitedWork{p.~\Go{L-en-f-23}{\FolioLabel{L-en}{23}}}{Adrien-Marie Legendre. Gordan names no title. Legendre treated these lines in Analyse des triangles tracés sur la surface d'un sphéroïde, Mémoires de l'Institut National de France, 1806, first semester, pp.~130–161.}
\CitedWork{pp.~\Go{L-en-f-23}{\FolioLabel{L-en}{23}}, \Go{L-en-f-24}{\FolioLabel{L-en}{24}}, \Go{L-en-f-25}{\FolioLabel{L-en}{25}}, \Go{L-en-f-26}{\FolioLabel{L-en}{26}}}{Carl Gustav Jacob Jacobi, Solution nouvelle d'un problème fondamental de Géodésie, Journal für die reine und angewandte Mathematik 53 (1857), pp.~335–341, published after his death by E.~Luther.\enspace\href{https://eudml.org/doc/147679}{\sffamily\footnotesize [Online]}}
\CitedWork{pp.~\Go{L-en-f-24}{\FolioLabel{L-en}{24}}, \Go{L-en-f-25}{\FolioLabel{L-en}{25}}, \Go{L-en-f-27}{\FolioLabel{L-en}{27}}, \Go{L-en-f-28}{\FolioLabel{L-en}{28}}, \Go{L-en-f-29}{\FolioLabel{L-en}{29}}, \Go{L-en-f-31}{\FolioLabel{L-en}{31}}}{Carl Gustav Jacob Jacobi, Fundamenta nova theoriae functionum ellipticarum, Königsberg: Bornträger, 1829.\enspace\href{https://archive.org/details/bub_gb_M-O9C0fKiWMC}{\sffamily\footnotesize [Online]}}
\CitedWork{p.~\Go{L-en-f-42}{\FolioLabel{L-en}{42}}}{Antoine Augustin Cournot, Traité élémentaire de la théorie des fonctions et du calcul infinitésimal, vol.~1, Paris: Hachette, 1841. The first chapter sets the \emph{fonctions empiriques} against the functions that are defined mathematically.\enspace\href{https://archive.org/details/traitlmentaired05courgoog}{\sffamily\footnotesize [Online]}}
\endgroup
\Subhead{1863. On the Transformation of the \(\Theta\)-Functions}\begingroup\small\raggedright
\CitedWork{p.~\Go{T-en-f-4}{\FolioLabel{T-en}{4}}}{Jacobi, Fundamenta nova, p.~176.\enspace\href{https://archive.org/details/bub_gb_M-O9C0fKiWMC}{\sffamily\footnotesize [Online]}}
\CitedWork{p.~\Go{T-en-f-7}{\FolioLabel{T-en}{7}}}{Johann Georg Rosenhain, Mémoire sur les fonctions de deux variables et à quatre périodes, qui sont les inverses des intégrales ultra-elliptiques de la première classe, Mémoires présentés par divers savants, second series, 11 (1851), pp.~361–468.}
\CitedWork{p.~\Go{T-en-f-12}{\FolioLabel{T-en}{12}}}{Carl Gustav Jacob Jacobi, Extrait d'une lettre adressée à M.~Hermite, Journal für die reine und angewandte Mathematik 32 (1846), pp.~176–181. Gordan gives vol.~30.\enspace\href{https://eudml.org/doc/147339}{\sffamily\footnotesize [Online]}}
\CitedWork{pp.~\Go{T-en-f-14}{\FolioLabel{T-en}{14}}, \Go{T-en-f-16}{\FolioLabel{T-en}{16}}}{Carl Friedrich Gauss, Summatio quarumdam serierum singularium, Göttingen, 1811 (read on 24 August 1808).\enspace\href{https://archive.org/details/bub_gb_PrY8cyqp4UEC}{\sffamily\footnotesize [Online]}}
\CitedWork{p.~\Go{T-en-f-16}{\FolioLabel{T-en}{16}}}{Peter Gustav Lejeune Dirichlet, Sur l'usage des intégrales définies dans la sommation des séries finies ou infinies, Journal für die reine und angewandte Mathematik 17 (1837), pp.~57–67.\enspace\href{https://eudml.org/doc/147010}{\sffamily\footnotesize [Online]}}
\CitedWork{p.~\Go{T-en-f-16}{\FolioLabel{T-en}{16}}}{Peter Gustav Lejeune Dirichlet, Sur l'usage des séries infinies dans la théorie des nombres, Journal für die reine und angewandte Mathematik 18 (1838), pp.~259–274.\enspace\href{https://eudml.org/doc/147050}{\sffamily\footnotesize [Online]}}
\endgroup
\Subhead{1875. On the System of Forms of Binary Forms}\begingroup\small\raggedright
\CitedWork{p.~\Go{F-en-f-1}{\FolioLabel{F-en}{1}}}{Paul Gordan, Beweis, dass jede Covariante und Invariante einer binären Form eine ganze Function mit numerischen Coefficienten einer endlichen Anzahl solcher Formen ist, Journal für die reine und angewandte Mathematik 69 (1868), pp.~323–354.\enspace\href{https://eudml.org/doc/148066}{\sffamily\footnotesize [Online]}}
\CitedWork{p.~\Go{F-en-f-1}{\FolioLabel{F-en}{1}}}{Paul Gordan, Die simultanen Systeme binärer Formen, Mathematische Annalen 2 (1870), pp.~227–280. Gordan gives vol.~3.\enspace\href{https://eudml.org/doc/156446}{\sffamily\footnotesize [Online]}}
\CitedWork{pp.~\Go{F-en-f-1}{\FolioLabel{F-en}{1}}, \Go{F-en-f-2}{\FolioLabel{F-en}{2}}, \Go{F-en-f-3}{\FolioLabel{F-en}{3}}, \Go{F-en-f-6}{\FolioLabel{F-en}{6}}, \Go{F-en-f-50}{\FolioLabel{F-en}{50}}}{Alfred Clebsch, Theorie der binären algebraischen Formen, Leipzig: B.\,G. Teubner, 1872.}
\CitedWork{p.~\Go{F-en-f-6}{\FolioLabel{F-en}{6}}}{Paul Gordan, Ueber die Bildung der Resultante zweier Gleichungen, Mathematische Annalen 3 (1871), pp.~355–414.\enspace\href{https://eudml.org/doc/156493}{\sffamily\footnotesize [Online]}}
\CitedWork{p.~\Go{F-en-f-12}{\FolioLabel{F-en}{12}}}{Arthur Cayley, A Second Memoir upon Quantics, Philosophical Transactions 146 (1856), pp.~101–126. Gordan gives only the volume.\enspace\href{https://doi.org/10.1098/rstl.1856.0008}{\sffamily\footnotesize [Online]}}
\CitedWork{p.~\Go{F-en-f-19}{\FolioLabel{F-en}{19}}}{Paul Gordan, Ueber die simultanen Invarianten binärer Formen, Mathematische Annalen 5 (1872), pp.~595–601.\enspace\href{https://eudml.org/doc/156589}{\sffamily\footnotesize [Online]}}
\CitedWork{p.~\Go{F-en-f-38}{\FolioLabel{F-en}{38}}}{H.~Krey, Die Invarianten und Covarianten der binären Formen siebenter Ordnung, Göttingen dissertation, Striegau: E.~Gröger, 1874.\enspace\href{https://catalog.crl.edu/Record/827c280c-cc46-515d-a44f-d462cb9f4430/Description?lng=en}{\sffamily\footnotesize [Online]}}
\CitedWork{p.~\Go{F-en-f-48}{\FolioLabel{F-en}{48}}}{Paul Gordan, Ueber Combinanten, Mathematische Annalen 5 (1872), pp.~95–122. Gordan gives vol.~3.\enspace\href{https://eudml.org/doc/156561}{\sffamily\footnotesize [Online]}}
\CitedWork{pp.~\Go{F-en-f-48}{\FolioLabel{F-en}{48}}, \Go{F-en-f-49}{\FolioLabel{F-en}{49}}}{Alfred Clebsch, Ueber eine Fundamentalaufgabe der Invariantentheorie, Abhandlungen der Königlichen Gesellschaft der Wissenschaften zu Göttingen 17 (1872), pp.~3–62. A short version is in Mathematische Annalen 5, pp.~427–434.\enspace\href{https://eudml.org/doc/135786}{\sffamily\footnotesize [Online]}}
\CitedWork{p.~\Go{F-en-f-50}{\FolioLabel{F-en}{50}}}{Paul Gordan, Ueber ternäre Formen dritten Grades, Mathematische Annalen 1 (1869), pp.~90–128.\enspace\href{https://eudml.org/doc/156398}{\sffamily\footnotesize [Online]}}
\CitedWork{p.~\Go{F-en-f-50}{\FolioLabel{F-en}{50}}}{Alfred Clebsch, Vorlesungen über Geometrie, edited by Ferdinand Lindemann, vol.~1, Leipzig: B.\,G. Teubner, 1876.}
\CitedWork{p.~\Go{F-en-f-50}{\FolioLabel{F-en}{50}}}{Arthur Cayley, On a theorem in Covariants, Mathematische Annalen 5 (1872), pp.~625–629.\enspace\href{https://eudml.org/doc/156591}{\sffamily\footnotesize [Online]}}
\endgroup
\clearpage
\Drop{edition}{0}{Texts, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{Texts, sources and credits}
\noindent Paul Gordan (1837–1912) published these three works as separate prints. \emph{\LA{De linea geodetica}} (Berlin: Gustav Schade, 1862) is his doctoral dissertation. With \emph{\foreignlanguage{ngerman}{Ueber die Transformation der \(\Theta\) Funktionen}} (Giessen: Wilhelm Keller, 1863) he obtained the right to lecture at Giessen. \emph{\foreignlanguage{ngerman}{Über das Formensystem binaerer Formen}} (Leipzig: B.\,G. Teubner, 1875) returns to the theorem of 1868 for which he is best known. All three are here from the first page to the last, with the dedication, the life and the theses of 1862 and the twelve theses of 1863. These twelve theses are a small print of their own, bound into two of the digitized copies.

\Subhead{Reading the texts}
The \Go{list-1}{contents} give the pages of every chapter or section in both languages. The numbers in the outer margin are the pages of the prints. Each opens the same printed page in the other language, as does the name of the language at the head of a page. The number of a chapter or a section opens the same place in the other language. References from one place to another are links.

\Subhead{The Latin and German texts}
They are AI transcriptions of the prints, compared throughout with these copies: for 1862 the one at \href{https://books.google.com/books?id=9u09AAAAcAAJ}{Google Books}; for 1863 two at Google Books, \href{https://books.google.com/books?id=ZYA_AAAAcAAJ}{one} with the theses and \href{https://books.google.com/books?id=jFJaAAAAYAAJ}{one} from Princeton University; for 1875 the one at the \href{https://archive.org/details/berdasformensys00gordgoog}{Internet Archive}. Spelling, letter-spaced words, italics and paragraphs follow the prints. Lines and pages are set anew. The \Go{misprints}{misprints of the prints} are kept. The ornaments of the prints are not reproduced. The words were also compared by script with a machine reading of the scans.

\Subhead{The English texts}
They are AI translations of the whole works, and their running text is new. The first translation was accurate, but often stiff. On 24 December 2026 the running text was translated again from the Latin and the German. The first translation is kept in the \href{https://github.com/KokunoYumeto/paul-gordan/tree/main/short-works/translation}{repository}, with a selection of passages that shows the original, the first English and the new one side by side. The formulas are those of the originals. Notes marked *) are Gordan's own. Footnotes that begin with “Translator's note” belong to the translation. The \Go{glossary}{glossaries} give the terms used, with a reference to a work in English for each.

The translator worked in whole paragraphs and had these glossaries. The main points of its instructions, which stand in full in the same place of the repository, were these. Every sentence is translated in full; nothing is left out and nothing is added. The formulas are copied, and a mistake of the original is translated as it stands and reported. People read such a book for the person who wrote it, so the English lets that person speak as they would today: with the same temper and the same pace, in words that people use now, neither old-fashioned nor slangy. The author's images stay. The English is exactly as formal as the author meant to sound. What the author stresses stays stressed, and a short sentence stays short. The terms follow the glossaries, and negations, conditions and words such as “at most” or “only” keep their exact force.

Two readers then compared all of the new English with the originals, sentence by sentence. Fourteen mistakes had been put into their copies on purpose, and they found all of them. What they reported was checked and corrected. These readings also showed misprints of the prints that had been overlooked; they are now in the \Go{misprints}{lists}.

\Subhead{Corrections found by calculation}
\emph{1862.} In \S\,9 of Chapter VII a sign is wrong (\Go{L-en-f-30}{p.~30}). It puts the factor \(\frac{1-2q}{1-\varepsilon}\) in place of \(\frac{1+2q}{1+\varepsilon}\) into the formulas for the longitude, there and in the chapters that follow. In formula V of Chapter IX the sign before the fraction must be minus (\Go{L-en-f-39}{p.~39}). With both corrected, the formulas give in Gordan's example \(l_0=60^\circ\,26'\,33{,}1''\), as does the integral itself; the print has \(43{,}97''\). The coefficients of \S\,6 of Chapter III were computed again (\Go{L-en-f-10}{p.~10}). The theorem of \S\,3 of Chapter V is proved there in a weaker form only (\Go{L-en-f-20}{p.~20}).\par\smallskip
\emph{1863.} The transformation formulas were tested numerically. In \Go{T-en-s-14}{\S\,14} a term \(2\beta_1\) is missing, and the last sentence of \Go{T-en-s-15}{\S\,15} does not hold in every case.\par\smallskip
\emph{1875.} In formula (IV) of \Go{F-en-s-4}{\S\,4} two indices are interchanged (\Go{F-en-f-12}{p.~12}). As printed it held in 43 of 143 cases tried, and with the correction in all 143. In \Go{F-en-s-17}{\S\,17} four coefficients are not right (\Go{F-en-f-40}{p.~40}); the conclusions drawn from these formulas stand. The list of the system \(B_3\) has 21 forms, not 20 (\Go{F-en-f-43}{p.~43}).\par\smallskip
The translator's notes at these places give the corrected forms.

\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent OpenAI models in ChatGPT and Codex (reasoning effort ultra; in Codex, GPT-5.6 Sol) made the first transcription and translation in 2026. Anthropic Claude Opus~5.6 (max) corrected the Latin text and its translation against the print, set and translated the two German texts anew, and read every page of the originals against the prints. The new English of the running text is by OpenAI GPT-6.2 Sol (max). The headings are by Claude Opus~5.6 (max), and the title pages and the dedication keep the first translation. The two readers of the new English were Claude Opus~5.6 (high). Claude Opus~5.6 (max) entered their corrections, compared the formulas of the two languages with each other by script, compiled the glossaries, the notation and the lists, and prepared this reader.\par\smallskip
\noindent Gordan's works are in the public domain. The project dedicates its rights in the transcription, translation, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The source files are also in the \href{https://github.com/KokunoYumeto/paul-gordan}{project's repository}.\par\endgroup

\end{document}